\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Growth tests on finite intervals and rigidity of interpolation for Abel transitions},pdfauthor={Etsuo Kato}}
\newcommand{\tightlist}{\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}}
\newcommand{\statement}[1]{\par\addvspace{9pt}\noindent\textbf{#1}\enspace\ignorespaces}
\begin{document}
\renewcommand{\labelitemi}{\(\bullet\)}
\begin{center}
{\LARGE\bfseries Growth tests on finite intervals and\\[3pt]
rigidity of interpolation for Abel transitions\par}
\medskip
{\large Etsuo Kato}\par
\smallskip
1 January 2027
\end{center}
\begin{abstract}
For exponential Abel transitions with nonconstant limiting drift, multiplication on the time line is definable if and only if a definable field-valued sequence has positive-gain blocks on which the largest upward step is arbitrarily small relative to the net gain. We prove algebraic independence for indexed shifts, translates and logarithms of a smooth clock and exclude their continuous algebraic combinations from this test. For analytic coordinates a restricted language gives unit speed for every nonconstant germ. Under the common-ray hypotheses of the companion d-minimality theorem, the step-to-gain ratio has a positive lower bound uniform in each definable family, and a larger comparison class realizes exactly the positive rational speeds. A smooth example with an isolated flat contact passes the test. For fixed analytic coordinates, every o-minimal interpolation of unit profiles has a smooth limiting density. This density determines the fractional shifts even between samples. The composition errors at the order cuts are bounded for each pair if and only if they vanish on a common tail for all phases. This rigidity follows from an exact commutation relation on a bounded time interval.


\end{abstract}

\section{Setting and relation to earlier tests}

Let \(E_r(x)=e^x-r\). On invariant open right rays suppose \[
 A(E_p(x))=A(x)+1,\qquad B(E_q(x))=B(x)+1,
\] where \(p,q\in\mathbb R\), \(p\ne q\), and \(A,B\) are \(C^2\) with positive derivatives. Write \(X=B^{-1}\) and \(H=A\circ X\) on suitable tails. We work in \(\mathcal M=(\mathbb R, <, +, H)\) with the graph of the partial function \(H\) and allow parameters. Write \(\mathsf M\) for definability of ordinary multiplication on this original \textbf{time line}.

Assume the continuous one-periodic drift \(P\) given by \(H(t)-t=P(t)+o(1)\) is nonconstant \cite[Lemma~3.1]{G}. This holds for real analytic coordinates \cite[Theorem~6.6]{T}, \cite[Fact 1.1]{G}. Then the time integers are definable \cite[Proposition~1.2]{G}.

Let \(K\) be the interpreted real exponential field of \cite[Lemma 1 and Theorem 2]{G3}, with its full induced structure. In estimates we identify its elements externally with numerical slopes. A time and the field element with the same numerical value belong to different sorts. Under \(\mathsf M\) the conversion \(\iota\) from the former to the latter is definable by taking the slope at zero of \(h\mapsto th\) for each time \(t\) \cite[Lemma 1 and the proof of Proposition 4]{G3}. We never assume this conversion in proving \(\mathsf M\).

By \cite[Theorem 3, (4) and (5)]{G3} there is a definable increasing bijection \(Y\) from a time tail onto a field tail, externally \(C^1\), with \[
 Y(t+1)<\exp_K^{\circ 2}(Y(t)),\qquad
 \exp_K(Y(t))<Y(t+2),\qquad Y'(t)=c\,v(Y(t)) \tag{1}
\] for all sufficiently large \(t\). Here \(v\) is positive, continuous and definable on a field tail, and \(c=|H''(a)|>0\) at the base point used in \cite{G3}. The derivative identity uses external numerical coordinates.

\textbf{Earlier tests.} The time-valued null-sequence criterion of \cite[Theorem~2.1]{G} uses first crossings of relative thresholds. The crossing argument of \cite[Proposition 8]{G2}, used in \cite[Theorem 11]{G2}, concerns time-valued sequences with vanishing differences. The quotient criterion in \cite[\S{}4]{G3} uses nondecreasing unbounded positive field values with successive ratios tending to one. For real-field precedents see \cite[Theorem~1.8]{Hi} and \cite[Remark (i)]{Mi}. Section 2 also derives the obstruction from the dimension theorem of Hieronymi and Miller \cite{HM}. The global growth and one-sided derivative conditions appear in \cite[Theorems 5 and 11]{G3}. All the multiplication tests here characterize the same property \(\mathsf M\). The block test uses individual steps and requires no dimension theorem.

\textbf{Two regularity regimes.} The criteria below apply to smoothness classes specified separately in each result. For analytic pairs on a common invariant ray with analytic continuation across its finite endpoint, \cite[Theorem~1.1]{G11} gives failure of \(\mathsf M\) even after adding all restricted analytic maps and every relation on the integers. In contrast, \cite[Proposition~5.2]{G11} produces smooth pairs with nonconstant drift and \(\mathsf M\). Thus the same tests bound the steps of every definable field sequence relative to its gains in the former regime and give genuine existence criteria in the latter. The tests and the algebraic independence proofs do not assume either application.

Sections 2--4 develop the criteria. Sections 5--8 analyze cancellations and continuous algebraic branches at several times. Sections 9 and 10 use the finite shifts and discrete sample bounds of \cite{G10}. Section 11 treats extrema and crossings on fixed windows. Section 12 combines the tests with \cite{G11} and examines the role of finite-order contact. Appendix A extracts a smooth limiting density from an o-minimal interpolation of unit profiles. In Appendix B we prove a normal form up to reparametrization and compare realizations for a fixed pair of coordinates. Theorem~B.8 shows that bounded composition errors force exact agreement, with no growth restriction on the structure.

\section{A scale-invariant criterion}

Fix a sufficiently late positive time integer \(N\). Sequences below are definable maps from the time integers \(j\ge N\) to \(K\). We may increase \(N\) when introducing a sequence. A block \([r,s]\) has integer endpoints \(N\le r<s\). Put \[
 g_b(r,s)=b_s-b_r,\qquad
 h_b(r,s)=\max_{r\le j<s}(b_{j+1}-b_j)_+,\qquad
 x_+=\max(x,0).
\] The maximum ranges over integers. For positive gain put \(Q_b(r,s)=h_b(r,s)/g_b(r,s)\). This ratio is unchanged by \(b\mapsto ub+w\) for \(u>0\) in \(K\).

\statement{Lemma~2.1 (transfer).} If a definable image in \(K\) of a definable subset of \(\{N,N+1,\ldots\}^d\) is dense in a nonempty open interval, then \(\mathsf M\) holds.

\par\addvspace{4pt}\noindent\emph{Proof.} Order tuples first by the sum of their coordinates and then lexicographically. Each initial segment before a tuple is finite. Give each image point its first tuple. Restrict to a bounded open subinterval of density and use a field-affine embedding of this interval into \(H'(I)\), where \(H'\) is a definable homeomorphism from a time interval \(I\) to an open field interval \cite[Lemma 1 and the proof of Proposition 4]{G3}. Pull back by \(H'\). The resulting dense set in a time interval has a definable ordering of type \(\omega\), since it is infinite and each point has finitely many predecessors. Apply \cite[Proposition~1.2]{G}.~\(\square\)

Alternatively, \(D=\{Y(j):j\ge N,\ j\text{ a time integer}\}\) is closed and discrete in \(K\) by monotonicity and divergence. Use \(Y^{-1}\) in each coordinate and extend the resulting map to \(D^d\) by zero. Then \cite[Theorem~1.1]{Hi} gives \(\mathbb Z_K\), and \cite[Proposition 4, (2) implies (1)]{G3} applies. Neither route uses \cite[Theorem~7.1]{G}.

\statement{Theorem~2.2.} The following are equivalent.

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\tightlist
\item
  \(\mathsf M\) holds.
\item
  Some sequence \(b\) admits blocks \([m_i,n_i]\) of positive gain with \(Q_b(m_i,n_i)\to0\).
\end{enumerate}

The blocks may be chosen externally. There is no bound on downward jumps and no prescribed scale for the gains. One may additionally require \(m_i\to\infty\) without changing the equivalence.

\par\addvspace{4pt}\noindent\emph{Proof.} For a single definable sequence form the definable set \[
 R_b=\left\{\frac{b_k-b_r}{b_s-b_r}:
 N\le r\le k\le s,\ b_s>b_r,\quad r,k,s\text{ time integers}\right\}.
\] Fix \(0<z<1\). On a positive-gain block \([r,s]\) write \(g=g_b(r,s)\) and take the first \(k\) with \(b_k-b_r\ge zg\). It exists since \(s\) qualifies, and \(k>r\). Minimality gives \[
 0\le\frac{b_k-b_r}{g}-z
 <\frac{b_k-b_{k-1}}{g}\le Q_b(r,s). \tag{2}
\] Thus condition (b) of the theorem makes \(R_b\) dense in \((0,1)\). Lemma~2.1 applies with \(d=3\). Only the full set of triples enters the definition.

Conversely, under \(\mathsf M\) take \(b_j=\iota(j)\). On \([m,2m]\) the ratio is \(1/\iota(m)\), which tends to zero.~\(\square\)

\statement{Corollary~2.3.} Failure of \(\mathsf M\) is equivalent to the following statement. For every sequence \(b\) there exists \(\kappa_b>0\) such that \[
 h_b(r,s)\ge\kappa_b\,g_b(r,s)
\] on every block of positive gain. In particular, gain at least \(\eta>0\) forces an upward step at least \(\kappa_b\eta\).

\par\addvspace{4pt}\noindent\emph{Proof.} If \(\mathsf M\) fails, Lemma~2.1 gives an open interval \((\alpha,\beta)\subset(0,1)\) missing \(R_b\). At the first crossing of \(\beta\) the preceding normalized value is at most \(\alpha\). Take \(\kappa_b=\beta-\alpha\). The converse follows from Theorem~2.2.~\(\square\)

The conclusion applies separately to \(-b\). Theorem~12.2 gives a uniform bound within each definable family under the analytic hypotheses there.

\subsection{Closed discrete domains and dimension}

\statement{Proposition~2.4 (closed discrete domains).} Let an expansion of the real field define an infinite closed discrete set \(D\subseteq[0,\infty)\), enumerated externally as \(d_0<d_1<\cdots\). It defines \(\mathbb Z\) if and only if some definable \(f:D\to\mathbb R\) gives a sequence \(b_j=f(d_j)\) with positive-gain blocks on which \(Q_b\to0\).

\par\addvspace{4pt}\noindent\emph{Proof.} Equation (2) makes the normalized ratios dense. They are obtained from triples in \(D^3\) by using their given order, with value zero assigned to invalid triples. Apply \cite[Theorem~1.1]{Hi}. Conversely, with \(\mathbb Z\) definable, every Borel set is definable with parameters \cite[\S{}1, ``The real projective hierarchy'']{HM}. In particular, the countable graph of \(d_j\mapsto j\) is definable, and this map gives \(Q_b(m,2m)=1/m\) for \(m\ge1\).~\(\square\)

For \(D=\{Y(j):j\ge N\}\) the correspondence between \(D\) and the time indices is definable via \(Y\). Thus \cite[Proposition 4, equivalence of (1) and (2)]{G3} recovers Theorem~2.2 from this general form.

\statement{Proposition~2.5 (dimension test).} Property \(\mathsf M\) holds if and only if some definable field-valued sequence has range of positive Assouad dimension. For a nonconstant nondecreasing sequence, the range has Assouad dimension one exactly when the infimum of \(Q_b\) over positive-gain blocks is zero.

\par\addvspace{4pt}\noindent\emph{Proof.} If \(Q_b\to0\) along some positive-gain blocks, then the range of \(b\) has Assouad dimension one. To see this, set \(\varepsilon=Q_b(r,s)<1/4\) and \(g=g_b(r,s)>0\). Apply (2) at thresholds \(2\nu\varepsilon\) for \(1\le \nu\le\lfloor1/(2\varepsilon)\rfloor-1\). The normalized crossing values lie in \[
 [2\nu\varepsilon,(2\nu+1)\varepsilon).
\] This gives at least \(1/(2\varepsilon)-2\) points of the range in \([b_r,b_s]\) separated by at least \(\varepsilon g\). If the Assouad dimension were less than one, some exponent \(\theta<1\) and constant \(C\) would bound this packing number by \(C\varepsilon^{-\theta}\) at every such scale \cite[\S{}4]{HM}, using center \(b_r\) and radius \(g\). This is impossible as \(\varepsilon\to0\), and the ambient line has dimension one. In particular, under \(\mathsf M\) the sequence \(b_j=\iota(j)\) has range of dimension one.

If \(\mathsf M\) fails, the induced expansion on \(K\) does not define \(\mathbb N_K\) by \cite[Proposition 4]{G3}. The graph of \(Y(j)\mapsto b_j\) is closed in \(K^2\) because its domain is closed discrete. Its projection onto the second coordinate is countable and hence has empty interior. By \cite[Theorem A]{HM} this projection has Assouad dimension zero. This proves the first equivalence and recovers the lower bound in Corollary~2.3. Compare \cite[Fact 1.1(2)]{HWX} for discrete ranges. Our projection argument allows nondiscrete ranges.

Suppose now that \(b\) is nondecreasing and \(Q_b\ge\kappa>0\) on every positive-gain block. Take \(0<\kappa\le1\). Every interval of length \(R\) contains an open gap in the range of length at least \(\kappa R/4\). Indeed, if the points of the range inside have diameter at most \(R/2\), one side has room for such a gap (the empty case is immediate). Otherwise choose two actual values more than \(R/2\) apart. Between them a step of size at least \(\kappa R/2\) gives an empty open interval by monotonicity.

For the relation between porosity and Assouad dimension see \cite{Fr}. Here is a direct proof in one dimension. Subdivide each interval into \(m_0>8/\kappa\) equal closed children, with \(m_0\) an integer. At least one child lies strictly in a gap. Iterating on a ball of radius \(R\) leaves at most \((m_0-1)^{\nu}\) occupied intervals of length \(2R/m_0^{\nu}\). Take the first \(\nu\) with this length less than \(r\), where \(0<r<R\). Each interval holds at most one point of an \(r\)-separated set, giving a packing bound with exponent \(\log(m_0-1)/\log m_0<1\). This proves the converse without assuming that extrema of the range are attained.~\(\square\)

\textbf{A sequence separating the tests.} List in increasing order the nonnegative integers whose ternary digits belong to \(\{0,2\}\). Under \(\mathsf M\) this field-valued sequence is definable by the Borel graph argument above. The \(2^k\) values below \(3^k\) are separated by at least two, so the range has Assouad dimension at least \(\log 2/\log 3\). Yet any two distinct endpoints first differing at the highest differing digit \(h\) (units at zero) lie in opposite subintervals of a common ternary interval of length \(3^{h+1}\). The intervening gap is at least \(3^h\), so \(Q_b\ge1/3\). Thus a single sequence can pass the positive-dimension test while failing the block test.

\subsection{Comparison with global tests}

\textbf{Fixed gains and slow sequences.} Equivalently, in Theorem~2.2(b) one can require gains at least a fixed \(\eta>0\) and \(h_b(m_i,n_i)\to0\). Sufficiency follows from Theorem~2.2. For necessity use \(b_j=\log_K\iota(j)\) on \([m,2m]\), with gain \(\log_K 2\) and largest step \(\log_K(1+1/\iota(m))\). In this fixed-gain version the starts automatically escape every finite set, since each recurring start would force its first subsequent positive step into every such block.

If \(b_{j+1}-b_j\to0\) and \(b\) has no finite limit, failure of the Cauchy criterion gives arbitrarily late pairs separated in value by a fixed positive amount. One orientation recurs arbitrarily late, so \(b\) or \(-b\) qualifies. This gives the field-valued analogue of \cite[Theorem 11(iv)]{G2}.

For example, take the definable strictly decreasing positive time sequence \(u_j\to0\) with \(u_{j+1}/u_j\to1\) in \cite[Theorem~2.1(2)]{G}. With \(a\) as in \S{}1, the definable field values \[
 b_j=-\log_K |H'(a+u_j)-H'(a)|
     =-\log u_j-\log c+o(1)
\] diverge with vanishing differences. The second equality is external and uses differentiability of \(H'\) at \(a\) with \(|H''(a)|=c>0\). This gives multiplication with parameters, the convention here. The conclusion in \cite{G} is parameter-free.

For the positive nondecreasing unbounded sequence of \cite[\S{}4]{G3}, suppose \(b_{j+1}/b_j\to1\). Starting at \(m\), stop at the first \(n\) with \(b_n\ge2b_m\). Then \[
 Q_b(m,n)\le 2\sup_{j\ge m}(b_{j+1}/b_j-1)\to0,
\] since \(b_j<2b_m\) before this crossing and the gain is at least \(b_m\). The same estimate with \(f\) the identity on a closed discrete positive range yields the sufficient direction of \cite[Theorem~1.8]{Hi}.

\textbf{Example.} Under \(\mathsf M\), use numerical conversion and set \(b_j=\log_K j\) on \([4^i,2\cdot4^i]\) for nonnegative integers \(i\), and \(b_j=2^j\) elsewhere. Here \(4^i=\exp_K(i\log_K4)\) after conversion, so the cases are definable. The selected blocks pass the fixed-gain test. For every sufficiently large \(i\) the gap \(2\cdot4^i<j<4^{i+1}\) contains consecutive integers. At every index in the gap, \(2^j\) exceeds all preceding values, so the running maximum doubles between consecutive gap indices. Thus the original differences are unbounded and the successive ratios of the running maximum do not tend to one.

\section{Exponential growth on selected blocks}

Write \(\ell_k=\log_K^{\circ k}\), with \(\ell_0\) the identity. All powers and logarithms below are in \(K\).

\statement{Theorem~3.1.} Property \(\mathsf M\) holds if and only if there exist a definable nondecreasing \(L\) on a field tail tending to infinity, blocks \([m_i,n_i]\) with \(m_i\to\infty\), and constants \(C_i>1\) such that, writing \(a_j=\ell_2(L(Y(j)))\) on a tail where \(L(Y(j))>\exp_K(1)\), \[
 L(\exp_K y)\le L(y)^{C_i}\qquad
 \text{for } y\in\{Y(j),\exp_K(Y(j))\},\quad m_i\le j<n_i,
\] and \[
 G_i=a_{n_i}-a_{m_i}>0,\qquad \frac{\log_K C_i}{G_i}\longrightarrow0.
\] In particular, for fixed \(C>1\) it suffices that \(G_i\to\infty\).

\par\addvspace{4pt}\noindent\emph{Proof.} Apply the bound twice and use (1) and monotonicity to obtain \[
 L(Y(j+1))\le L(\exp_K^{\circ2}(Y(j)))\le L(Y(j))^{C_i^2}.
\] Taking two logarithms gives \(0\le a_{j+1}-a_j\le2\log_K C_i\). Hence \(Q_a(m_i,n_i)\le2\log_K C_i/G_i\to0\).

Conversely, under \(\mathsf M\) take \(L=\iota\circ Y^{-1}\) as in \cite[Theorem 5]{G3}. By (1), \(L(\exp_K y)<L(y)+2\le L(y)^2\) eventually. Take \(C_i=2\), let \(m_i\) tend to infinity and choose \(n_i>m_i\) with \(G_i\ge i\) for \(i\ge1\), using divergence of \(a_j\).~\(\square\)

The sampled points lie in \([Y(m_i),\exp_K(Y(n_i-1))]\), so a bound throughout this interval suffices. A fixed factor \(a_{n_i}\ge\lambda a_{m_i}\) with \(\lambda>1\) forces \(G_i\to\infty\). Divergent differences can also occur with ratios tending to one. For the converse witness above take the first \(n_i\) with \(G_i\ge\sqrt{a_{m_i}}\). The overshoot is at most \(2\log_K 2\). Thus on these blocks the additive condition holds while the fixed-factor condition fails. The global test \cite[Theorem 5(3)]{G3} allows nonmonotone \(L\) by taking a tail infimum. Bounds confined to selected points do not control that infimum, and here monotonicity is explicit.

\section{A local derivative test}

\statement{Theorem~4.1.} Property \(\mathsf M\) holds if and only if there exist a definable \(J\) on a field tail, blocks \([m_i,n_i]\) with \(m_i\to\infty\), and constants \(C_i>0\) satisfying the following conditions. On each \([Y(m_i),Y(n_i)]\) the function \(J\) is continuous, and in its interior it is differentiable with \[
 J'(y)\le C_i/v(y).
\] For \(b_j=J(Y(j))\) one has \(g_i=g_b(m_i,n_i)>0\) and \(C_i/g_i\to0\).

\par\addvspace{4pt}\noindent\emph{Proof.} On the interior of the corresponding time interval the chain rule and (1) give \((J\circ Y)'(t)\le cC_i\). Continuity at the endpoints permits the mean value theorem on each unit subinterval. Thus \(Q_b(m_i,n_i)\le cC_i/g_i\), and Theorem~2.2 applies.

Conversely, under \(\mathsf M\) take \(J=c\,\iota\circ Y^{-1}\), with \(c\) regarded as a parameter in \(K\). This is a primitive of \(1/v\) by (1), as in \cite[Theorem 6]{G3}. Use \(C_i=1\) and \(n_i=2m_i\) with \(m_i\to\infty\). The gain is \(c\,\iota(m_i)\).~\(\square\)

For a fixed bound \(C>0\) the gain condition is precisely \(g_i\to\infty\). Unlike the global test \cite[Theorem 11]{G3}, this imposes no limit on \(J\) along the full tail. Neither the blocks nor the bounds in Theorems 3.1 and 4.1 need to vary definably.

\section{Fixed logarithms after changes of time}

The divergence of \((J\circ Y)'\) rules out a fixed derivative bound. For variable bounds one must also compare the derivative with the gain. We do this by estimating the last step.

\statement{Proposition~5.1.} Let \(S\) be a definable, eventually differentiable time map with \(S(t)\to\infty\) and \(S'(t)\ge s_0>0\) eventually. For each fixed integer \(k\ge0\) put \[
 J=\ell_k\circ Y\circ S\circ Y^{-1},\qquad F=J\circ Y.
\] Then \(F'/F\to+\infty\). For \(b_j=F(j)\) one has \[
 Q_b(m,n)\longrightarrow1\qquad(n\to\infty),\quad\text{uniformly in } N\le m<n,
\] where \(N\) is sufficiently large. Consequently \(b\) cannot witness Theorem~2.2, and \(J\) can serve neither as \(L\) in Theorem~3.1 nor as a witness in Theorem~4.1, even for variable bounds.

\par\addvspace{4pt}\noindent\emph{Proof.} First put \(F_k(t)=\ell_k(Y(t))\). In external coordinates set \(x=X(t)\), \(x_0=x\) and \(x_{r+1}=\log(x_r+q)\). Differentiating the Abel equation for \(B\) and iterating gives \[
 B'(x)=\frac{B'(x_{k+1})}{\prod_{r=0}^{k}(x_r+q)}.
\] By \cite[\S{}\S{}2--3]{G3}, \(B'(u)\to0\), \(Y(t)\sim x\) and \(Y'(t)\sim1/B'(x)\). For each fixed \(r\), \(\ell_r(Y(t))\sim x_r+q\) by successive logarithms. Thus \[
 \frac{F_k'(t)}{F_k(t)}
 =\frac{Y'(t)}{\prod_{r=0}^{k}\ell_r(Y(t))}
 \sim\frac{1}{B'(x_{k+1})}\longrightarrow+\infty .
\] This uses one more inverse iterate than the derivative estimate following \cite[Theorem 11]{G3}. Since \(F=F_k\circ S\), the chain rule multiplies this logarithmic derivative at \(S(t)\) by \(S'(t)\ge s_0\).

Eventually \(F\) is positive and increasing. The mean value theorem for \(\log F\) gives \(F(n-1)/F(n)\to0\). For all sufficiently late \(m<n\), \[
 1-\frac{F(n-1)}{F(n)}
 \le\frac{F(n)-F(n-1)}{F(n)-F(m)}
 \le Q_b(m,n)\le1.
\] The upper bound follows from monotonicity, since the gain is the sum of the nonnegative steps. The lower bound depends only on \(n\), giving uniformity. For bounded \(n\) only finitely many blocks remain and each ratio is positive. Hence \(\inf_{N\le m<n}Q_b(m,n)>0\). This excludes Theorem~2.2 and, by the mean value estimate in \S{}4, Theorem~4.1. In Theorem~3.1 the sampled sequence would be \(\ell_{k+2}(Y(S(j)))\). The same proof with \(k+2\) excludes it, since \S{}3 would force its ratios to tend to zero.~\(\square\)

\textbf{Examples of \(S\).} Positive rational dilations and translations satisfy the hypotheses. So does the time change \(T(t)=H^{-1}(H(t-1)+1)\) of \cite[Theorem 7]{G3}. We use \(\delta=q-p\) throughout the main text. The parameter called \(\delta\) in \cite{G8}, \cite{G9} and \cite{G11} has the opposite sign. In particular, \[
 X(T(t))=E_p(X(t-1))=X(t)+\delta,\qquad
 T'(t)=\frac{B'(x+\delta)}{B'(x)}\to1.
\] The limit follows by integrating \(B''/B'=O(1/x)\) over a bounded displacement \cite[\S{}2]{G3}. Thus \(T\) acts by translation in the \(X\) coordinate. Its inverse also has derivative tending to one. Finite compositions of these maps qualify by the chain rule.

This covers \(\ell_k\circ D_\rho\) for \(D_\rho(y)=Y(\rho Y^{-1}(y))\) with fixed positive rational \(\rho\), and \(\ell_k\circ Y\circ T\circ Y^{-1}\). By \cite[Corollary 5]{G6}, the existence of a definable family containing \(D_\rho\) as germs for infinitely many distinct positive rational \(\rho\) is equivalent to \(\mathsf M\).

\statement{Corollary~5.2 (positive combinations).} All three exclusions in Proposition~5.1 persist for field functions built from its candidates by finitely many positive linear combinations, products and positive constant powers. The starting functions may have different \(S\) and \(k\). One may also apply any fixed number of further logarithms at any stage. The same holds for exponentiation by \(\exp_K\), addition of any fixed real constant, and precomposition by \(Y\circ S\circ Y^{-1}\) with \(S\) as in Proposition~5.1.

\par\addvspace{4pt}\noindent\emph{Proof.} After composition with \(Y\), consider the property that \(U(t)\to\infty\) and, for every fixed integer \(r\ge0\), \[
 \Lambda_r(U)=\frac{U'/U}{\prod_{j=1}^r\log^{\circ j}U}\longrightarrow+\infty .
\] The empty product is one. The expression on the right is the logarithmic derivative of \(\log^{\circ r}U\). Proposition~5.1 gives the property for every starting function by replacing \(k\) by \(k+r\). A logarithm shifts \(r\) by one. All logarithms are taken on tails depending on the fixed order. Adding a constant leaves each \(\Lambda_r\) asymptotically unchanged. For \(e^U\), \(\Lambda_0=U'\to\infty\) and \(\Lambda_r(e^U)=\Lambda_{r-1}(U)\) for \(r\ge1\). Replacing \(U\) by \(U\circ S\) gives \((\Lambda_r(U)\circ S)S'\), which still tends to infinity.

For a positive linear combination \(U=\sum_i c_i U_i\) or a product of positive powers \(U=\prod_i U_i^{c_i}\), take finitely many inputs and fixed \(c_i>0\). At each late \(t\) choose \(\mu\) with \(U_{\mu}(t)=\max_i U_i(t)\). All inputs eventually exceed one and have positive derivatives. For the sum, \[
 \frac{U'}U\ge\frac{c_{\mu}}{\sum_i c_i}\frac{U_{\mu}'}{U_{\mu}},
\] and for the product the same inequality holds with coefficient \(c_{\mu}\). Moreover \(U\le(\sum_i c_i)U_{\mu}\) for the sum and \(U\le U_{\mu}^{\sum_i c_i}\) for the product. Thus for each fixed \(r\) the denominator product in \(\Lambda_r(U)\) is at most a constant times the corresponding product for \(U_{\mu}\), by taking successive logarithms. The constants are uniform over the finite choices of \(\mu\). Consequently \(\Lambda_r(U)\ge C_r\min_i \Lambda_r(U_i)\) eventually for some \(C_r>0\). No differentiation of a maximum is needed. Divergence of \(U\) is preserved as well.

Now use \(r=0\) for the sampled sequence and derivative tests, and \(r=2\) for the growth test. The last-step argument of Proposition~5.1 applies in each case. All these sampled ranges also have Assouad dimension zero by Lemma~6.1 below.~\(\square\)

\section{Differences and quotients}

For a field function \(J\), write \(F=J\circ Y\). In this section exclusion means that \(F(n)\) cannot witness Theorem~2.2 or the positive-dimension criterion of Proposition~2.5, and \(J\) cannot witness Theorem~3.1 or 4.1. These are statements about particular expressions, even in structures where \(\mathsf M\) holds.

\statement{Lemma~6.1 (sparse samples).} Suppose a real sequence is eventually constant or has the form \(b_n=b_*+e_n\), with \(b_*\) constant, \(e_n\) eventually of fixed nonzero sign and \[
 |e_{n+1}/e_n|\to0\quad\text{or}\quad |e_{n+1}/e_n|\to\infty .
\] Its range has Assouad dimension zero, so it admits no sequence of positive-gain blocks along which \(Q_b\to0\).

\par\addvspace{4pt}\noindent\emph{Proof.} After translation and possibly reflection the tail consists of positive points separated by a factor of at least two in increasing order. In an interval of length \(2R\), an \(r\)-separated selection has at most one point below \(r\), at most \(1+\log_2(4R/r)\) points in \([r,4R]\), and at most one above \(4R\). This logarithmic bound for \(0<r<R\) gives dimension zero, unchanged by finitely many extra values. Apply the packing implication of Proposition~2.5.~\(\square\)

Thus the lemma applied to \(F(n)\) excludes the block and derivative tests. To exclude the growth test it suffices additionally to apply it to \(\ell_2(F(n))\) when \(F\) tends to positive infinity.

\subsection{Distinct time scales}

\statement{Theorem~6.2.} Let \(S_i\) satisfy Proposition~5.1, let \(k_i\ge0\) be fixed integers and put \[
 W_i(t)=\ell_{k_i}(Y(S_i(t))),\qquad u_i(t)=S_i(t)-k_i
 \quad(1\le i\le d).
\] Suppose after reordering that \(u_{i+1}(t)-u_i(t)\ge\eta>0\) eventually for every adjacent pair. Every quotient of two finite real linear combinations of monomials \[
 \prod_{i=1}^d W_i(t)^{\gamma_i},\qquad \gamma_i\in\mathbb R,
\] with nonzero denominator after collecting equal exponents, is excluded in the sense defined above. In particular this covers every rational expression defined on a tail in the functions \(Y(\rho_i t+a_i)\) for distinct pairs \((\rho_i,a_i)\) with \(\rho_i\) positive rational and \(a_i\) real. Here the field candidate is obtained by composing the expression with \(Y^{-1}\).

\par\addvspace{4pt}\noindent\emph{Proof.} We use only comparisons of values. The identity \(X(s+1)=e^{X(s)}-q\) and \(Y(s)\sim X(s)\) give, for fixed \(j\ge0\), \[
 \log^{\circ j} W_i(t)\sim X(u_i(t)-j).
 \tag{3}
\] Indeed taking a logarithm changes a multiplicative \(1+o(1)\) error to an additive \(o(1)\), and \(\log X(s)=X(s-1)+o(1)\). Also \[
 (\log X)'(s)=1/(X(s)B'(X(s)))\longrightarrow\infty
\] because \(xB'(x)=xB'(\log(x+q))/(x+q)\to0\). Thus \(X(s+h)/X(s)\to\infty\) uniformly for \(h\ge h_0>0\). In particular \(\log W_i=o(\log W_{i+1})\). Each expression in (3) has successive integer ratio tending to infinity, since \(u_i(t+1)-u_i(t)\) is bounded below by a positive constant.

Order exponent vectors by their last differing coordinate. For two distinct monomials the logarithm of their ratio is asymptotic to the last nonzero exponent difference times the corresponding \(\log W_i\). Each nonzero sum therefore has a unique leading term and is eventually nonzero. If numerator and denominator have the same leading vector, subtract the ratio of their leading coefficients from the quotient and collect again. Either the result vanishes identically or the leading vectors now differ. Thus any nonconstant quotient is \(d_0+E\) with \(E\) eventually of fixed sign and \[
 \log |E(t)|\sim\gamma\log W_i(t)
\] for some \(\gamma\ne0\). By (3) the successive differences of this logarithm tend to positive or negative infinity according to the sign of \(\gamma\). Lemma~6.1 applies. If \(F\to+\infty\), then \(\gamma>0\) and \(\ell_2(F(t))=\ell_2(W_i(t))+\log\gamma+o(1)\), so (3) also gives the required conclusion for the twice-logged samples. Constants are immediate.~\(\square\)

For example, \((Y(t+1)+Y(t))/(Y(t+1)-Y(t))\) tends to one. Removing one exposes the small remainder \(2Y(t)/(Y(t+1)-Y(t))\). The theorem treats even this centered sequence. Equal effective times, such as those of \(Y(t)\) and \(\log Y(t+1)\), require a different argument.

\subsection{Translations whose time separation vanishes}

\statement{Theorem~6.3.} Assume further that \(A,B\) are \(C^\infty\) on their rays. Let \(T\) be the change of time in \S{}5. Every quotient of two real linear combinations of \(1\) and finitely many \(Y(T^m(t))\), \(m\in\mathbb Z\), with denominator not identically zero as a germ, is excluded. This includes arbitrary finite differences of the translates.

\par\addvspace{4pt}\noindent\emph{Proof.} Set \(x=X(t)\) and \(f(x)=Y(B(x))\). Then \(Y(T^m(t))=f(x+m\delta)\), where \(\delta=q-p\ne0\). For fixed \(h\) the time displacement \(B(x+h)-B(x)\) tends to zero, so Theorem~6.2 does not separate these translates.

\textbf{Step 1. A smooth main term.} Put \(L_0(x)=-\log A'(x)\). We claim \[
 f(x)=x+L_0(x)+c_0+O(e^{-x}),\qquad c_0=-\log(c|\delta|).
 \tag{4}
\] Here \(c=|H''(a)|\). Indeed, in the construction of \cite[\S{}\S{}2--3]{G3}, \(f(x)=-\log\Upsilon(\mathcal D(x))\) with \(\Upsilon(h)=|H'(a+h)-H'(a)|=ch+O(h^2)\) for \(h>0\) small and \[
 \mathcal D(x)=|A(e^x-q)-A(e^x-p)|
 =|\delta|e^{-x}A'(x)(1+O(e^{-x})).
\] For the latter estimate integrate \(A''/A'=O(1/y)\) over a bounded displacement from \(y=e^x-p\) and use \(A'(e^x-p)=e^{-x}A'(x)\). Since \(A'\) is bounded on a tail, taking logarithms proves (4). We will use only the values of its error term.

\textbf{Step 2. Derivative estimates.} For every fixed \(r\ge1\), \[
 L_0^{(r)}(x)\sim (-1)^{r-1}(r-1)!\,x^{-r}.
 \tag{5}
\] Differentiating the Abel equation first gives \(L_0(x)=\log(x+p)+L_0(\log(x+p))\). Set \(z=\log(x+p)\). Repeated differentiation gives \[
 (x+p)^r L_0^{(r)}(x)=(-1)^{r-1}(r-1)!+
 L_0^{(r)}(z)+\sum_{j=1}^{r-1}a_{rj}L_0^{(j)}(z)
\] with constant coefficients, by applying \(d/dz-r\) to the right side to pass from \(r\) to \(r+1\). Inductively the lower derivatives tend to zero. To bound the derivative of order \(r\), choose a tail starting at \(b\) with \(z\le x-1\) and \((x+p)^{-r}\le1/2\). For \(x\ge e^b-p\) the recurrence bounds its absolute value by a constant plus one half of \(|L_0^{(r)}(z)|\). Iteration stops in \([b,e^b-p]\), where continuity gives a bound. Substitution gives \(O(x^{-r})\) and then (5).

\textbf{Step 3. Surviving coefficients.} Write a linear combination as \(V(x)=w+\sum_i c_i f(x+h_i)\) with distinct \(h_i=m_i\delta\), and put \(M_j=\sum_i c_i h_i^j\) (with \(h_i^0=1\)). If \(M_0\ne0\), then \(V\sim M_0x\) by (4) and \(L_0=O(\log x)\). If \(M_0=0\), then \(V\to w+M_1\). After subtracting this limit, unless all \(c_i\) vanish, let \(r\ge1\) be the first index with \(M_r\ne0\). It exists by the Vandermonde determinant. Taylor expansion of \(L_0\) alone through order \(r\), with remainder \(O(x^{-r-1})\) by (5) on bounded translates, gives \[
 V(x)-(w+M_1)\sim\frac{(-1)^{r-1}M_r}{r x^r}.
 \tag{6}
\] In particular \(Y(T(t))-Y(t)-\delta\sim\delta/X(t)\). For the forward difference \(\Delta_T V=V\circ T-V\) and every fixed \(r\ge2\), this gives \[
 \Delta_T^rY(t)\sim(-1)^{r-1}(r-1)!\,\delta^r X(t)^{-r}.
\] Indeed the \(r\)-th difference annihilates powers of degree below \(r\) and sends the degree-\(r\) monomial to \(r!\delta^r\) in the \(x\) coordinate. The moments here concern fixed translations of \(f\) in \(x\). The filters of \cite[Theorem 5]{G2} sample a defect on time windows of varying width.

\textbf{Step 4. Quotients.} Every nonzero linear combination has a leading term \(C x^j\) with \(j\in\{1,0,-1,-2,\ldots\}\). For equal orders in a quotient, subtract the ratio of leading coefficients. The new numerator is again a linear combination and either vanishes or has strictly lower order. Thus a nonconstant quotient differs from a constant by a term asymptotic to \(C x^j\) with \(C\ne0\) and nonzero integer \(j\). As \(X(n+1)/X(n)\to\infty\), Lemma~6.1 applies. In the positive divergent case \(\ell_2 F(t)=\log\log X(t)+\log j+o(1)\), and \(\log\log X(t)\sim X(t-2)\) gives the same conclusion.~\(\square\)

\subsection{The limit of an unrestricted exclusion}

\statement{Theorem~6.4.} Even with the additional requirements \(S(t)-t\to0\) and \(S'(t)\to1\), each of the following is equivalent to \(\mathsf M\).

\begin{itemize}
\tightlist
\item
  There exists a definable eventually differentiable \(S\) with these limits for which \(Y(S(t))-Y(t)\) witnesses all four tests.
\item
  There exists such an \(S\) for which \(Y(S(t))/Y(t)\) witnesses all four tests.
\end{itemize}

Here a witness means the time samples for the block and dimension tests and the corresponding field function for the growth and derivative tests. The two maps \(S\) may differ.

\par\addvspace{4pt}\noindent\emph{Proof.} Sufficiency follows already from Theorem~2.2. Assume \(\mathsf M\). Define \[
 S_+(t)=Y^{-1}(Y(t)+\iota(t)),\qquad S_\times(t)=Y^{-1}(\iota(t)Y(t)).
\] The difference for \(S_+\) and the quotient for \(S_\times\) both equal \(\iota(t)\). The samples have \(Q(m,2m)=1/m\) and dimension one. The field function \(\iota\circ Y^{-1}\) is the witness of \S{}3 and has derivative \(1/(cv)\) in \S{}4.

It remains to check the two limits. In external coordinates write \(x=X(t)\), \(z=X(S(t))\). We have \(t=B(x)=O(\log x)\) since \(B'(x)=O(1/x)\) \cite[\S{}2]{G3}. From \(Y\sim X\) we get \(z/x\to1\) in the additive case and \(z/x\sim t\) in the multiplicative case. In particular \(z\ge x\) and \(\log(z/x)=O(1+\log t)\). Differentiating the Abel equation gives \[
 \frac{B'(z)}{B'(x)}=\frac{x+q}{z+q}
 \frac{B'(\log(z+q))}{B'(\log(x+q))}\sim\frac{x}{z}.
\] Indeed integration of \(B''/B'=O(1/u)\) bounds the logarithm of the last ratio by \(O((1+\log t)/\log x)=o(1)\) in absolute value. The same two logarithmic arguments give \[
 S(t)-t=B(\log(z+q))-B(\log(x+q))=o(1)
\] by \(B'(u)=O(1/u)\). Finally \(Y'(t)/Y'(S(t))\sim x/z\) by \cite[Theorem 3]{G3}. Differentiation now gives \[
 S_+'=\frac{Y'(t)+1}{Y'(S_+(t))}\to1,\qquad
 S_\times'=\frac{Y(t)+tY'(t)}{Y'(S_\times(t))}\to1,
\] since \(Y'\to\infty\) and \(Y(t)/Y'(t)\sim xB'(x)\to0\).~\(\square\)

The constructions use the very conversion one seeks to recover. They supply no unconditional witness. They show why closeness to the identity and derivative control alone cannot justify a general exclusion.

\section{Cancellation at a common effective time}

Throughout \S{}\S{}7--8 assume \(A,B\) are \(C^\infty\) as in Theorem~6.3. No bound on \(p\) or \(q\) is required. All asymptotic comparisons in the proofs are external. We identify continuous functions that agree on a tail and refer to their equivalence classes as germs. Put \[
 F_m(t)=Y(T^m(t)),\qquad W_k(t)=\ell_k(Y(t+k)),\qquad W_0=F_0.
\] Here \(m\) is an integer and \(k\) a nonnegative integer, both fixed. The common effective time of the \(W_k\) is \(t\).

\statement{Theorem~7.1.} For any fixed integers \(M\ge0\) and \(d\ge1\), the germs \[
 F_{-M},\ldots,F_M,\quad W_1,\ldots,W_d
\] are algebraically independent over \(\mathbb R\). Every rational expression in them is excluded in the sense of \S{}6. More precisely, every nonconstant such expression is \(b_*+E(t)\) with \(b_*\) constant, \(E\) eventually of fixed nonzero sign and \[
 \log |E(t)|\sim\gamma X(t+j),\qquad j\in\mathbb Z,\quad \gamma\ne0. \tag{7}
\]

The difficulty is to rule out cancellation to every algebraic order among the translates. We establish this first, then separate the much smaller differences between successive \(W_k\).

Theorem~7.1 includes the exclusion in Theorem~6.3. We give the direct proof there because (4)--(6) explain the first surviving terms and supply estimates for the general case.

\subsection{A polynomial identity for derivatives}

Set \(\lambda=L_0+c_0\), \(s_j(x)=\lambda^{(j)}(x)\) for \(j\ge1\), \(x=X(t)\), \(x_0=x\), \(x_{i+1}=\log(x_i+p)\), and \(D=x+p\). In particular \(x_i\sim X(t-i)\) for each fixed \(i\). Equation (5) and its proof give \[
 \lambda(x)=x_1+\lambda(x_1),\qquad
 D^j s_j(x)=V_j(s(x_1)),\qquad
 V_1=1+s_1,\quad V_{j+1}=(\partial-j)V_j, \tag{8}
\] where \(\partial s_i=s_{i+1}\) and \(\partial\) is extended by the product rule. Each \(V_j\) equals \(s_j\) plus an affine function of the lower derivatives. We use the same letters \(s_i\) for independent indeterminates when forming polynomials.

\statement{Lemma~7.2.} Give \(s_j\) weight \(j\). A homogeneous polynomial \(\Pi\) of positive weight \(w\) satisfying \(\Pi(V)=\Pi\) is zero.

\par\addvspace{4pt}\noindent\emph{Proof.} For a smooth function \(L\) write \(\Pi[L]=\Pi(L',L'',\ldots)\). Consider increasing smooth local diffeomorphisms \(\varphi\) satisfying, for all \(L\), \[
 \Pi[-\log\varphi'+L\circ\varphi]=(\varphi')^w \Pi[L]\circ\varphi .
\] The chain rule gives closure under composition and inversion on appropriate intervals. Positive dilations satisfy the identity by homogeneity. For \(\varphi(x)=\log x\) the derivatives on the left are \(x^{-j}V_j(s(\log x))\) with \(s_j=L^{(j)}\), so the hypothesis gives the identity. Thus it holds for \(x\mapsto\exp(e^\tau\log x)\) on \(x>0\).

Differentiating at \(\tau=0\), with \(\xi=x\log x\), yields \[
 \sum_j \Pi_{s_j}(-\xi'+\xi L')^{(j)}
 =w\xi' \Pi[L]+\xi(\Pi[L])'.
\] The terms containing \(\xi\) cancel by the chain rule and those containing \(\xi'\) by weighted homogeneity. If \(n\) is the largest index occurring in \(\Pi\), the remainder is \[
 \sum_{i=2}^{n+1}\xi^{(i)}
 \left(-\Pi_{s_{i-1}}+\sum_{j=i}^n \binom{j}{i}s_{j-i+1}\Pi_{s_j}\right)=0.
\] At each \(x>0\) every finite derivative tuple can be prescribed by a polynomial \(L\). Holding this tuple fixed while varying \(x\), the functions \(\xi^{(i)}=(-1)^i(i-2)!x^{1-i}\) are linearly independent. At \(i=n+1\) we obtain \(\Pi_{s_n}=0\), a contradiction. The only remaining possibility is a constant, hence zero.~\(\square\)

\statement{Lemma~7.3.} Every nonzero polynomial in \(x,\lambda,s_1,s_2,\ldots\) evaluates asymptotically to \[
 C x_0^{n_0}\cdots x_l^{n_l},\qquad C\ne0,\quad n_i\in\mathbb Z. \tag{9}
\] Here \(n_0\) is its highest degree for the grading \(\deg x=1\), \(\deg\lambda=0\), \(\deg s_j=-j\).

\par\addvspace{4pt}\noindent\emph{Proof.} First treat a polynomial \(R(s)\) using the \textbf{positive} weights of Lemma~7.2. Induct on its lowest weight \(w\). For \(w=0\) its limit is its nonzero constant term. Otherwise, with lowest component \(\Pi\), (8) gives \[
 R(s(x))=D^{-w}\big(\Pi(V(s(x_1)))+O(D^{-1})\big).
\] The highest weight of \(\Pi(V)\) is \(w\), with component \(\Pi\). Its lowest weight is strictly smaller by Lemma~7.2. Apply induction at \(x_1\). The resulting monomial dominates \(D^{-1}\) since it is bounded below in absolute value by a negative power of \(x_1\). This proves (9) in this case.

For a general polynomial \(R\) switch to the signed grading in the statement. Let \(n\) be its top degree and let \(\mathcal Q(\lambda,s)\) be the top component evaluated at \(x=1\). This is nonzero because the grading determines the exponent of \(x\) from the other exponents. Substitution using \(x=D-p\) and (8) yields \[
 R(x,\lambda(x),s(x))=D^n\big(R_1(x_1,\lambda(x_1),s(x_1))+O(D^{-1}x_1^{\beta_0})\big),
 \quad R_1(x,\lambda,s)=\mathcal Q(x+\lambda,V(s))
\] for some finite \(\beta_0\), since \(\lambda(x)=O(x_1)\) and the \(V_j(s(x_1))\) are bounded. Write \(\mathcal Q=\sum_a\lambda^a \mathcal Q_a(s)\), omitting zero coefficients. In each \(\mathcal Q_a(V)\) let \(h_{(a)}\) be the lowest component for the positive grading, of weight \(w_a\ge0\). The top signed component of \(R_1\) is \[
 \sum_{a:\ a-w_a=\max_{a'}(a'-w_{a'})}x^a h_{(a)}(s).
\] It contains no \(\lambda\). The summands have distinct powers of \(x\), and the retained \(w_a\) are distinct. On repeating the substitution at \(x_1\), the leading coefficient is therefore the nonzero polynomial \(\sum_{\mathrm{retained}} h_{(a)}(V)\) evaluated at \(s(x_2)\), since \(V\) is invertible triangular. The first part applies. Its monomial dominates the second substitution error, and the resulting expression at \(x_1\) dominates the first error. Finally \(D\sim x\) and \(x_1+p\sim x_1\).~\(\square\)

\subsection{Proof of Theorem~7.1}

\textbf{Step 1. Separate the logarithms.} Write \(u_i=X(t+i)\) for \(i\ge0\), and \(Z_k=W_k-W_{k+1}\). By (4) and (8), \(W_0-W_1\sim\log x\) and \[
 W_1=x+(x+\lambda(x)-q)e^{-x}+O(x^2e^{-2x}).
\] For each fixed \(k\), \(W_k\sim x\). The mean value theorem applied to the two logarithms defining the difference gives \(Z_k(t)\sim Z_{k-1}(t+1)/u_1\) for \(k\ge1\). Consequently \[
 Z_k\sim\frac{u_{k-1}}{\prod_{i=1}^k u_i}
 \quad(k\ge1),\qquad
 Z_1\sim xe^{-x},\qquad
 Z_k\sim\frac{e^{-u_{k-1}}}{\prod_{i=1}^{k-2}u_i}\quad(k\ge2). \tag{10}
\] In particular \(W_d=x+O(xe^{-x})\), \(\log Z_k\sim-u_{k-1}\) for \(k\ge1\), and each \(Z_{k+1}\) is smaller than every positive power of \(Z_k\).

\textbf{Step 2. Evaluate polynomials in the translates and \(W_d\).} For \(h=m\delta\) and fixed \(N\), (4)--(5) imply \[
 F_m=x+\lambda(x)+h+\sum_{j=1}^N \frac{h^j}{j!}s_j(x)+O(x^{-N-1}).
\] Let \(R\) be a nonzero polynomial of total degree \(b\) in the translates and \(W_d\). Form the polynomial \(R_N\) by the displayed substitution without the error and by replacing \(W_d\) by \(x\). At \(N=2M\) the affine change of variables is invertible. Indeed \(W_d\) supplies \(x\) and the remaining matrix has entries \(h^j/j!\) for \(0\le j\le2M\), hence is Vandermonde up to column factors. Thus \(R_{2M}\ne0\).

For \(N>2M\) setting all additional derivative variables to zero recovers \(R_{2M}\). If its top signed degree is \(n_*\), then \(R_N\) has top signed degree \(n\ge n_*\). Fix \(N\) so large that \(b-N-2<n_*-1\). The error on evaluating the polynomial is \[
 O\big(x^{b-1}(x^{-N-1}+xe^{-x})\big)
\] by telescoping each product. By Lemma~7.3 the main term has size \(x^{n+o(1)}\). This proves (9) for the actual evaluation of \(R\) and avoids any convergence assumption on an infinite Taylor series.

\textbf{Step 3. Combine the scales.} The linear change from \(W_1,\ldots,W_d\) to \(Z_1,\ldots,Z_{d-1},W_d\) is invertible. Expand a nonzero polynomial in powers of the \(Z_k\). Every nonzero coefficient has the leading form (9) by Step 2. Among the exponent tuples choose the lexicographically smallest starting at \(Z_{d-1}\) and reading downwards. By (10) its term dominates all the others, since \(Z_1\) is smaller than every inverse power of \(x\) and each successive scale dominates all preceding ones in absolute logarithmic size. This also works with no \(Z\) variables when \(d=1\). We have proved algebraic independence and a leading equivalent \[
 C\prod_{k=1}^{d-1} Z_k^{a_k}\prod_{i=0}^l x_i^{n_i}. \tag{11}
\]

\textbf{Step 4. Center the quotient.} Divide the two leading equivalents. If all exponent differences vanish, subtract the nonzero limiting coefficient ratio from the quotient. The new numerator either vanishes identically or has the form (11), now with a quotient tending to zero. Otherwise no centering is needed. Since \(\log x_i\sim X(t-i-1)\) and \(\log Z_k\sim-X(t+k-1)\), the largest time shift with nonzero exponent gives (7). Hence successive absolute ratios of the centered samples tend to zero or infinity. Lemma~6.1 applies. For \(F\to+\infty\) we also have \(\ell_2 F\sim X(t+j-1)\), excluding the growth test.~\(\square\)

\subsection{Two cancellations}

First, \[
 \frac{W_0-W_1}{\log W_1}
 =1+\frac{\log\log x+O(\log\log\log x)}{\log x}.
\] The next iterated logarithm matters in the error term. Second, Taylor expansion as in Theorem~6.3 gives \[
 F_0\Delta_T^2 F_0+\delta(\Delta_T F_0-\delta)
 =\delta^2(xs_2(x)+s_1(x))+O(x^{-2}\log x)
 \sim-\frac{\delta^2}{x(\log x)^2}.
\] Indeed (8) gives \(xs_2+s_1=x s_2(x_1)/D^2+p(1+s_1(x_1))/D^2\), and \(s_2(x_1)\sim-1/x_1^2\). Both examples involve a smaller scale after the leading cancellation.

\section{Continuous algebraic branches at multiple integer times}

The following elementary argument uses the comparison of scales familiar from Hardy fields (compare \cite{Ro}). It only requires continuity of the chosen branch on a tail. This distinction lets us retain arbitrary \(p\ne q\) and smooth coordinates.

\statement{Lemma~8.1.} Suppose every nonzero element of a field of continuous real germs has a leading equivalent equal to a nonzero constant times a finite monomial in \(X(t+j)\), \(j\in\mathbb Z\), with rational exponents. Every continuous real germ satisfying a nontrivial polynomial equation over that field is either zero or has the same property.

\par\addvspace{4pt}\noindent\emph{Proof.} Let \(f\) satisfy \(\sum_i a_i f^i=0\) with finitely many nonzero coefficient germs. Discard zero coefficients and restrict the tail so that each remaining coefficient never vanishes. After removing the smallest power of the indeterminate, the remaining polynomial has nonvanishing constant term. Where \(f\ne0\) it satisfies that polynomial. By continuity this nonzero set is both open and relatively closed on the tail. We may assume it is the entire tail.

If there are \(\nu\ge2\) terms, the two largest absolute terms differ by a factor at most \(\nu-1\). Thus \(|f|\) lies between fixed positive multiples of one of finitely many monomials, obtained from the leading equivalents of \(|a_i/a_j|^{1/(j-i)}\) for \(i<j\). Distinct exponent vectors give ratios tending to zero or infinity. After merging equal vectors these closed bands are disjoint on a tail. Continuity and connectedness select a single band, of scale \(M(t)\). Substitute \(f=M z\) and divide by the largest monomial scale among \(a_i M^i\). The coefficients converge to those of a nonzero polynomial. All cluster values of \(z\) are roots, and \(|z|\) is bounded above and away from zero. The cluster set is connected by continuity on a tail, so it is a singleton.~\(\square\)

\statement{Corollary~8.2.} The exclusions of Theorem~7.1 extend to continuous real germs algebraic over its field.

\par\addvspace{4pt}\noindent\emph{Proof.} The scales \(x_i\) are equivalent to \(X(t-i)\) and (10) expresses \(Z_k\) up to equivalence as a monomial in the positive shifts and \(X(t)\). Thus (11) gives the hypothesis of Lemma~8.1. If the leading equivalent is a constant, apply the lemma again after subtracting that constant. Unless the germ was constant, the centered monomial has a nonzero exponent, giving (7) with a rational coefficient. The argument after (11) applies.~\(\square\)

\statement{Theorem~8.3.} For each fixed \(d\ge2\) the same exclusion holds for every continuous real germ algebraic over \[
 \mathbb R(W_0,W_1,\ldots,W_d,\exp_K W_1,\log_K W_1).
\]

\par\addvspace{4pt}\noindent\emph{Proof.} We replace the generators by quantities with multiplicatively independent leading scales. Write \[
 \begin{aligned}
 G&=\exp_K W_1=Y(t+1),& L&=\log_K W_1,\\
 J_*&=W_0-W_1-L,& Z&=Z_1,\\
 \alpha&=\frac{H'''(a)}{2H''(a)},& \kappa&=2\alpha\,\operatorname{sgn}\delta.
 \end{aligned}
\] Smoothness ensures that \(H'''(a)\) exists. Here \(G\) is a unit time shift, distinct from \(F_1=Y\circ T\). Define \[
 \begin{aligned}
 Q&=G(GZ-W_0)-\tfrac12 W_0^2+\tfrac\delta2,&
 Q_2&=-\tfrac2\delta(W_1+p)Q-1,\\
 Q_3&=(L+p)Q_2-1,&
 R_5&=J_*Q_3-1 .
 \end{aligned}
\] We prove \[
 G\sim X(t+1),\quad W_0\sim X(t),\quad L\sim X(t-1),
 \quad J_*\sim X(t-2),\quad R_5\sim1/X(t-3). \tag{12}
\]

\textbf{First cancellation.} Set \(\epsilon=e^{-x}\), \(y=\log(e^x-\delta)\) and \(a_*=A'(x)\). Thus \(E_q(x)=E_p(y)\) and \(\mathcal D(x)=|A(y)-A(x)|\). Since \(y-x=-\delta\epsilon-\delta^2\epsilon^2/2+O(\epsilon^3)\) and \(A''/A'=-s_1\), Taylor expansion gives \[
 \mathcal D(x)=|\delta|a_*\epsilon
 \left(1+\tfrac\delta2(1+s_1(x))\epsilon+O(\epsilon^2)\right).
\] The relative remainder is uniform on the displacement by \(A'''/A'=s_1^2-s_2\) and bounded variation of \(\log A'\) there. Since \(\Upsilon(h)=ch(1+\alpha h+O(h^2))\) for \(h>0\), \[
 W_0=x+\lambda(x)-\epsilon\left(\tfrac\delta2(1+s_1(x))+
 \alpha|\delta|a_*\right)+O(\epsilon^2).
\] Put \(u=e^x-q\) and \(l=y+\lambda(y)\). By (4) and (8), \(G=u+l+O(e^{-u})\) and \(l=x+\lambda(x)-\delta\epsilon(1+s_1(x))+O(\epsilon^2)\). Also \(W_2=\log u+O(e^{-u})\) by the expansion of \(W_1(t+1)\). Expanding \(-\log(1-l/G)\) gives \[
 GZ=l+\frac{l^2}{2G}+O(x^3/G^2),\qquad
 Q=-\tfrac\delta2s_1(x)+\alpha|\delta|a_*+O(x^3e^{-x}).
\] Indeed \(G(l-W_0)\) contributes \(-\delta(1+s_1(x))/2+\alpha|\delta|a_*+O(xe^{-x})\), and \(l^2-W_0^2=O(xe^{-x})\). In particular \(GZ-W_0\sim x^2/(2G)\).

\textbf{Two slower scales.} Write \(D_1=s_1-\kappa A'\). Then \((x+p)D_1(x)=1+D_1(x_1)\) by (8) and the Abel equation. Using \(W_1=x+O(xe^{-x})\) and \(L=x_1+O(1/x)\) gives \[
 Q_2=D_1(x_1)+O(x^4 e^{-x}),\qquad
 Q_3=D_1(x_2)+O(1/x)=\frac{1+D_1(x_3)}{x_2+p}+O(1/x).
\] Moreover \(J_*=x_2+x_3+\lambda(x_3)+O(1/x)\) by (8). Since \(x_3/x_2=o(1/x_3)\) and \(A'(z)=o(1/z)\) by the differentiated Abel identity, we get \[
 R_5=D_1(x_3)+o(1/x_3)\sim1/x_3.
\] This proves (12).

\textbf{Recovering the generators.} From \(G,W_0,L,J_*,R_5\) recover \(W_1=W_0-L-J_*\), then solve successively for \(Q_3,Q_2,Q,Z\) and \(W_2=W_1-Z\). All divisors are eventually nonzero by (12), \(W_1\sim x\) and \(\delta\ne0\). For \(d>2\) add \(Z_2,\ldots,Z_{d-1}\) to recover the remaining \(W_k\). Each \(Z_k\) introduces the new highest shift \(X(t+k)\) with exponent \(-1\) in (10). Thus the leading exponent vectors are linearly independent over \(\mathbb Q\). Distinct monomials in the new generators have distinct leading scales, so every nonzero polynomial has one dominant term. This gives a field of germs satisfying Lemma~8.1. Centering as in Corollary~8.2 finishes the proof.~\(\square\)

Theorem~8.4 adds the nonzero translates and a backward shift simultaneously, using the first cancellation just proved. Continuity in this argument controls switching between branches. No assertion about arbitrary pointwise choices of algebraic roots is intended.

\subsection{Simultaneous adjunction of translates and a backward shift}

\statement{Theorem~8.4.} For any finite set \(\mathcal I\subset\mathbb Z\) containing zero and any fixed \(d\ge2\), the germs in (13) are algebraically independent over \(\mathbb R\). \[
 (F_m)_{m\in \mathcal I},\quad W_1,\ldots,W_d,\quad
 G=Y(t+1),\quad L=\log_K W_1,\quad U=Y(t-1). \tag{13}
\] Every nonconstant continuous real germ algebraic over the field they generate satisfies (7) after centering and fails all four tests of \S{}6. There is no condition on \(\kappa\). Subfamilies are covered by inclusion.

We use two observations. One more scale, \(A'(x)\), suffices for the smooth factor in the backward shift. The linear part of that shift measures a polynomial average, independent of finitely many point evaluations.

\statement{Lemma~8.5.} Put \(\beta(x)=A'(x)\) and \(z=x_1\). Every nonzero polynomial in \(x,z,\allowbreak\lambda(x),\allowbreak\beta(x),\allowbreak s_1(x),\ldots,s_N(x)\), allowing negative powers of \(x\), has a leading equivalent \[
 C \beta(x)^k\prod_{i=0}^l x_i^{n_i},\qquad C\ne0,\quad k,n_i\in\mathbb Z. \tag{14}
\] Its absolute size is \(x^{n+o(1)}\) where \(n\) is the highest signed degree, assigning \(z\) degree zero and \(\beta\) degree \(-1\) in addition to the grading of Lemma~7.3.

\par\addvspace{4pt}\noindent\emph{Proof.} For comparison we allow rational powers. We have \[
 \beta(x_i)=(x_i+p)^{-1}\beta(x_{i+1}),\qquad
 -\log \beta(x_i)\sim x_{i+1}
\] by (8) and \(\lambda(x_{i+1})=O(x_{i+2})\). In a ratio of two monomials rewrite \(\beta(x)\) as \(\beta(x_{l+1})\prod_{i=0}^l(x_i+p)^{-1}\) with \(l\) large enough for both. The first nonzero adjusted exponent \(n_i-k\) gives leading logarithm \((n_i-k)x_{i+1}\). If the cutoff is strictly beyond both supports this detects every nontrivial ratio. At the minimal cutoff, if all vanish and \(k\ne0\), the leading logarithm is \(-k x_{l+2}\). Thus distinct vectors separate even when every visible power cancels.

First omit \(z\) as an independent input. Collect powers of \(\beta\) and apply Lemma~7.3 to each coefficient. The comparison just proved gives a unique dominant term, of the stated size since \(\beta(x)=x^{-1+o(1)}\). Now allow \(z\). Clear negative powers of \(x\) and evaluate the leading homogeneous part at formal \(x=1\). This leaves a nonzero polynomial since the omitted exponent is determined. Substituting \(x=D-p\) and (8), its other inputs become \[
 z,\quad z+\lambda(z),\quad \beta(z),\quad V_j(s(z))
\] after extraction of \(D^n\). This substitution is invertible triangular in the indicated indeterminates. The case without an extra logarithmic input, now at \(z\), gives a nonzero leading equivalent bounded below in magnitude by a negative power of \(z\). The remaining terms inside the factor \(D^n\) are \(O(D^{-1}z^a)\) for some fixed \(a\). Finally \(\beta(z)=D \beta(x)\). This proves (14) and the size assertion.~\(\square\)

\textbf{Proof of Theorem~8.4.} Replace \(W_2,\ldots,W_d\) by \[
 \mathsf c_1=-2Q/\delta,\quad Z_2,\ldots,Z_{d-1}.
\] The change is rationally invertible since the coefficient of \(W_2\) in \(Q\) is \(-G^2\). The first cancellation in Theorem~8.3 gives \(\mathsf c_1=s_1(x)-\kappa \beta(x)+O(x^3e^{-x})\). First leave aside \(G\) and the \(Z_k\). Make the further invertible change to the list \[
 W_1,\ L,\ F_0-W_1,\ \mathsf c_1,\quad
 \Delta_m=F_m-F_0-m\delta\ (m\in \mathcal I\setminus\{0\}),\quad
 \Delta_-=U-(F_0-W_1).
\]

\textbf{Finite expansions.} Up to errors \(O(x^{-N-1})\) for each fixed \(N\ge1\), the first three entries are \[
 x,\quad z+\sum_{j=1}^N\frac{(-1)^jp^j}{jx^j},\quad\lambda(x).
\] The next entries are \(s_1-\kappa \beta\) and \(P_N(m\delta)\), where \(P_N(u)=\sum_{j=1}^N s_j u^j/j!\). To handle the last entry, the exact displacement at time \(t-1\) is \(|A(x+\delta)-A(x)|\) since \(E_p(X(t-1))=x+\delta\). Put \[
 I_x=\int_0^1\exp[-(\lambda(x+v\delta)-\lambda(x))]\,dv,\qquad
 \psi(h)=\Upsilon(h)/(ch).
\] The smooth right extension has \(\psi(0)=1\) and \(\psi'(0)=\alpha\). It follows directly from the definition of \(Y\) that \[
 U=\lambda(x)-\log I_x-\log\psi(|\delta|\beta(x)I_x). \tag{15}
\] Replace the difference inside the integral by \(P_N(v\delta)\) and expand the two negative logarithms in (15), retaining weights at most \(N\) for positive weights \(j\) on \(s_j\) and \(1\) on \(\beta\). This gives a polynomial for \(\Delta_-\) with zero constant and ordinary linear part \[
 \int_0^1 P_N(v\delta)\,dv-\alpha|\delta|\beta. \tag{16}
\] Indeed (5) bounds the Taylor remainder uniformly for \(0\le v\le1\). The integral tends to one, \(\beta=O(x^{-1})\), and \(s_j=O(x^{-j})\). Ordinary Taylor expansion through degree \(N\) of the smooth outer functions followed by deletion of higher weights therefore costs \(O(x^{-N-1})\). The difference \(F_0-W_1-\lambda(x)\) is exponentially small up to a polynomial factor.

\textbf{Why a term survives.} Set \(\beta=0\) formally. On polynomials \(\Pi\) with \(\Pi(0)=0\) the linear forms \[
 \Pi'(0),\quad (\Pi(m\delta))_{m\in \mathcal I\setminus\{0\}},\quad
 \int_0^1\Pi(v\delta)\,dv
\] are independent already in some finite degree \(N_0\). The derivative and point evaluations are independent by interpolation of \(\Pi(u)/u\) at zero and the nonzero nodes. One can take \(N_0=2|\mathcal I|\), the degree of the following test polynomial. The polynomial \(u^2\prod_{m\in \mathcal I\setminus\{0\}}(u-m\delta)^2\) kills those forms and has strictly positive average for either sign of \(\delta\).

Take a nonzero polynomial of total degree \(D_{\mathrm{pol}}\) in the changed list. Regard its first three variables as independent coefficients \(x,\widetilde L,\lambda\) and take its lowest ordinary homogeneous part in the remaining variables. After the finite substitutions, setting \(\beta=0\) and \(s_j=0\) for \(j>N_0\), this part in the derivative variables is its evaluation on the independent linear forms above. It is nonzero and identical for every \(N\ge N_0\). Higher ordinary degrees cannot affect it. Hence the top signed degree of the full substituted polynomial is bounded below by a fixed integer \(n_*\), for instance the degree of any one surviving monomial. Replacing \(\widetilde L\) by \(z+\sum_{j=1}^N(-1)^jp^j/(jx^j)\) preserves the top degree since the top substitution is just \(\widetilde L\mapsto z\).

Choose \(N\ge N_0\) with \(D_{\mathrm{pol}}-N-2<n_*-1\). Each input is \(O(x)\), so the evaluation error is \(O(x^{D_{\mathrm{pol}}-N-2})\). Lemma~8.5 now gives (14) for the actual polynomial. In particular the proof needs no infinite jet convergence.

\textbf{Restoring the larger shifts.} In a polynomial in \(G,Z_2,\ldots,Z_{d-1}\) each nonzero coefficient just treated has logarithmic magnitude \(O(\log x)\). We have \(\log G\sim x\) and \(\log Z_k\sim-X(t+k-1)\) by (10). Comparing the largest differing index first gives a unique dominant term. This proves algebraic independence, also in the original list by rational invertibility.

For quotients the leading scales are (14) times powers of \(G,Z_2,\ldots,Z_{d-1}\). Even with rational exponents every nontrivial ratio of distinct scales has logarithm asymptotic to \(\gamma X(t+j)\) with \(\gamma\ne0\), by the comparison in Lemma~8.5 and the larger shifts just considered. The band and cluster-set proof of Lemma~8.1 applies verbatim to this group of positive scales, which is closed under rational powers. Subtract a constant leading limit if present and reapply the argument. This gives (7) for every nonconstant branch. Step 4 of \S{}7.2 gives all four exclusions.~\(\square\)

\subsection{Arbitrary finite sets of integer times and logarithms}

\statement{Theorem~8.6.} Assume the smooth hypotheses of \S{}7. Take any finite sublist, without repeated indices, of \[
 \ell_k(Y(T^m(t+j)))\qquad(j,m\in\mathbb Z,\ k\in\mathbb Z_{\ge0}). \tag{17}
\] The germs in (17) are algebraically independent over \(\mathbb R\). Every nonconstant continuous real germ algebraic over their field satisfies (7) after centering, with \(\gamma\in\mathbb Q\setminus\{0\}\), and fails the four tests of \S{}6.

Theorem~8.6 contains the independence and exclusion conclusions of Theorems 7.1, 8.3 and 8.4. Indeed \(F_m=Y(T^m(t))\), \(W_k=\ell_k(Y(t+k))\), \(G=\exp_K W_1=Y(t+1)\), \(L=\ell_2(Y(t+1))\) and \(U=Y(t-1)\) all occur in (17). We keep the earlier proofs for their explicit cancellations and for the ingredients of the descent, especially Lemmas 7.2, 7.3 and 8.5 and (15)--(16). In particular the six functions \[
 Y(t-2),\ Y(t-1),\ Y(t),\ \log_K Y(t+1),\ \log_K Y(t),\ \ell_2(Y(t+1))
\] are covered. The order of operations in (17) matters. We first add \(j\) to time, then apply \(T^m\), then evaluate \(Y\) and take \(k\) logarithms.

The proof starts at the \textbf{latest actual time}, even when that time occurs only inside many logarithms. One descent removes the next earlier clock value by the average in (15). It leaves all still earlier values intact. Derivatives of arbitrarily high but finite order separate the new average and the translates from coefficients already present. We first record the fact about nested logarithms used at each descent.

\statement{Lemma~8.7.} Let \(c_0,\ldots,c_{r-1}\) be independent constant symbols and put \[
 d_0=w,\qquad d_{i+1}=\log(1+d_i/c_i)
\] as formal series at \(w=0\). Then \(d_1,\ldots,d_r\) are algebraically independent over \(\mathbb R(c_0,\ldots,c_{r-1},w)\). The same holds when \(c_0\) is replaced by \(1\) and the coefficient field omits \(c_0\).

\par\addvspace{4pt}\noindent\emph{Proof.} A relation would specialize after clearing denominators to a nonzero polynomial relation for some positive real constants. At those constants the series converge near zero and the identity continues along the positive axis. As \(w\to\infty\), \(d_i\sim\log^{\circ i} w\) for \(i\ge1\). Distinct monomials in \(w,d_1,\ldots,d_r\) separate by the first differing exponent in that order, a contradiction. For any finite list of distinct monomials the matrix of their Taylor coefficients thus has a nonzero maximal minor using finitely many rows. Otherwise the decreasing kernels of finite row truncations would stabilize at a nonzero subspace. This minor remains nonzero after extension of the coefficient field, with \(w\) still a formal variable.~\(\square\)

\textbf{Auxiliary assertion.} Use \(x=X(t)\), \(\beta=A'\), and write \(\ell_i(u)=\log^{\circ i}u\) externally, \(\ell_0(u)=u\). For an integer \(h\ge0\) consider any finite selection from the following list, where all displayed jet and logarithm indices \(i\) are positive. The indices \(r,m,k\) are integers. \[
\begin{aligned}
 &x,\ \lambda(x),\ \beta(x),\ s_i(x),\ \ell_i(x),\ \ell_i(x+\lambda(x)),\\
 &\ell_k(Y(T^m(t-r))) &&(0\le r\le h,\ m\ne0,\ k\ge0),\\
 &\ell_k(Y(t-r)) &&(1\le r\le h,\ k\ge0).
\end{aligned} \tag{18}
\] Every nonzero polynomial has a leading equivalent of form (14), with integer exponents. The current unlogged clock \(Y(t)\) is deliberately absent. We may enlarge any initial segment of jet or logarithm indices as needed. In passing to \(t-1\), all nonzero translates with \(r\ge1\) and all unmodified entries with \(r\ge2\) pass unchanged with lag \(r-1\). The unmodified entries with \(r=1\) are expanded by (15).

\textbf{A preliminary base case.} For \(x,\lambda,\beta,s_i,\ell_i(x)\) alone this follows by induction on the largest plain logarithm index, starting with Lemma~8.5 without \(z\). Give all logarithms degree zero. Extract the highest signed degree \(n\) as in that lemma, putting \(x=1\) in the top component, and use \(v=X(t-1)=\log(x+q)\). At the coefficient level the substitution is \[
 \begin{aligned}
 \ell_1(x)&\mapsto v,& \ell_i(x)&\mapsto \ell_{i-1}(v)\quad(i>1),\\
 \lambda(x)&\mapsto v+\lambda(v),& x\beta(x)&\mapsto \beta(v),\\
 x^js_j(x)&\mapsto V_j(s(v)).
 \end{aligned} \tag{19}
\] These are leading substitutions after division by \(x^n\). Indeed \(z-v=O(x^{-1})\) and (5), (8) and \(\beta'=-s_1 \beta\) give error \(O(x^{-1}v^C)\) for some fixed \(C\). Include \(\ell_1(x)\) before this substitution, enlarging the finite list if necessary. Its image \(v\) separates the two inputs \(\ell_1(x)\) and \(\lambda(x)\). The change is triangular and injective, and the induction hypothesis at \(v\) dominates the error. To return to (14), \(\beta(v)\sim(x+p)\beta(x)\) and the iterated shifted logarithms starting at \(v\) are equivalent to \(x_1,x_2,\ldots\).

\textbf{Proof of the auxiliary assertion.} Proceed by induction on \(h\). At \(h=0\) the descent below ends in the preliminary base case. In formulas write \(\lambda=\lambda(x)\), \(l_i=\ell_i(x)\) and, when \(h\ge1\), \(a_i=\ell_i(\lambda)\). Treat \(\lambda,l_i,a_i\) as independent symbols of degree zero for now. Retain all nonzero translates and their logarithms at earlier times and all unmodified clock logarithms at times \(t-2\) and earlier as separate symbols of degree zero. These will pass unchanged to the next stage.

\textbf{Formal substitutions.} Use a variable \(u=1/x\) of weight one, with weights \(1,j\) on \(\beta,s_j\). Allow finitely many negative powers of \(u\). At each weight there are only finitely many terms. The following series mean the compatible finite Taylor polynomials at each weight.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For \(\ell_i(x+\lambda)\) use \(l_i+e_i\), where \(e_1=\log(1+\lambda u)\) and \(e_{i+1}=\log(1+e_i/l_i)\).
\item
  For the current nonzero translates use \(x+\lambda+m\delta+\mathcal P(m\delta)\) with \(\mathcal P(w)=\sum_{j\ge1}s_j w^j/j!\), by (4)--(5). Here \(\mathcal P(w)\) is formal in the jet variables, with a finite polynomial at each weight. No convergence in \(w\) is assumed. For their logarithms use step 1 with \(\lambda\) in \(e_1\) replaced by \(\lambda+m\delta+\mathcal P(m\delta)\).
\item
  If \(h\ge1\), substitute \(\lambda+D_*\) for \(Y(t-1)\), where \(D_*\) is the positive-weight expansion of the last two terms of (15). Its linear part is (16) at each truncation. Use \(a_i+d_i\) for \(\ell_i(Y(t-1))\), with \(d_0=D_*\) and \(d_{i+1}=\log(1+d_i/a_i)\), where \(a_0=\lambda\).
\end{enumerate}

\textbf{Injectivity before evaluation.} Fix a nonzero input polynomial, and let \(J\) bound its explicitly named derivative indices. Step 1 alone is injective by Lemma~8.7 with \(w=\lambda u\), since \(u\) is a free variable and \(\lambda\ne0\) in the coefficient field. For the other steps take as many high derivative variables \(s_j\), \(j>J\), as there are distinct current nonzero translation nodes plus one if the average is needed. They can be chosen so that the linear parts of \(\mathcal P(m\delta)\) and, when present, \(D_*\) on those variables have full rank. Indeed, on polynomials divisible by \(w^{J+1}\) the nonzero point evaluations are independent by interpolation. The average is independent of them by testing an even power \(w^{2J+2}\) times the product of squared differences from those nodes. This gives a full-rank minor in finite degree. If several depths occur for the same nonzero \(m\), count the node only once.

Set all unused high variables to zero. Let \(F\) be the rational function field in the formal slow symbols of degree zero (\(\lambda,l_i,a_i\) and the retained earlier entries), and let \(s_{\mathrm{lo}},s_{\mathrm{hi}}\) denote the finite low and selected high lists. Work in \[
 F[[u,\beta,s_{\mathrm{lo}},s_{\mathrm{hi}}]][u^{-1}].
\] Keep \(u,\beta,s_{\mathrm{lo}}\) fixed and replace the selected high variables by \(J_m=\mathcal P(m\delta)\) and, when needed, \(D_*\). Before localizing at \(u\), this change has zero constant term and a block triangular linear part with invertible diagonal blocks. Successive ordinary homogeneous degrees determine its formal inverse. The change therefore remains invertible after localization. We need no weight estimates on the inverse.

First eliminate the possibility of a relation in \(D_*\) and its logarithmic increments, when present. Lemma~8.7 applies with \(w=D_*\) and constants \(\lambda,a_1,\ldots\). These increments are independent of \(u,J_m\) and the low jets. A polynomial relation over series in those separate variables would give a nonzero relation over the slow coefficient field by taking a nonzero coefficient in the separate variables. Thus it suffices to check the translates and step 1.

After this elimination the only inputs involving \(J_m\) are those of step 2. Their expressions and the other remaining inputs belong to \[
 F[\beta,s_{\mathrm{lo}},(J_m)_m][[u]][u^{-1}].
\] In this ring the substitution \(J_m=R_m-\lambda-m\delta\) is a polynomial translation at each power of \(u\), with a polynomial inverse. The entries become \(u^{-1}+R_m\) and \(l_i\) plus nested increments starting with \(\log(1+uR_m)\). Set \(w_m=uR_m\). The map \[
 u^k R^\nu\longmapsto u^{k-|\nu|}w^\nu
 \quad\text{into}\quad F[\beta,s_{\mathrm{lo}}]((u))\big[\!\big[(w_m)_m\big]\!\big]
\] is injective. For each fixed multi-index \(\nu\) the exponents of \(u\) remain bounded below, and the source exponent is recovered from \(\nu\) and the target exponent. Now \(u^{-1}+R_m=(1+w_m)/u\) is affine in \(w_m\). Apply Lemma~8.7 one node at a time with constants \(l_i\), using the fraction field of the ring of series in the other variables as coefficient field. Step 1 supplies the remaining independence. Thus the specialization to the selected high jets is nonzero, so the full original series is nonzero. The translation was applied only in the displayed polynomial coefficient ring. In the original variables weights are bounded below, with finitely many terms per weight, so a least nonzero weight exists.

\textbf{Descent and errors.} Let \(-n\) be the lowest weight present, so the leading size before evaluating slow coefficients is \(x^n\). In this component put \(u=1\), replacing \(s_j,\beta\) by their normalized variables \(x^js_j,x\beta\). There is no loss of a monomial because the weight determines the power of \(u\). Apply (19), and in addition \[
 a_i\mapsto \ell_i(v+\lambda(v)).
\] These substitutions are injective on the formal coefficient expressions. The plain logarithms yield \(v\) and its plain logarithms, \(\lambda\) yields \(v+\lambda(v)\), and the \(a_i\) yield a separate list. Denominators arising from the Taylor coefficients are products of powers of \(\lambda,l_i,a_i\) and constants. Their substituted values are eventually nonzero. The unchanged earlier inputs are exactly among the allowed inputs of (18) at \(v\) with depth \(h-1\). When \(h=0\) there are no \(a_i\) or earlier inputs.

For clarity, after division by \(x^n\) the evaluation equals this nonzero rational coefficient at \(v\) plus \(O(x^{-1}v^C)\) for some finite \(C\). To see this, truncate each expansion through positive weight \(N\) with \(N>2D_{\mathrm{pol}}+|n|+2\), where \(D_{\mathrm{pol}}\) is the original total degree. For each input the omitted error is \(O(x^{-N-1}v^{C_N})\) by (4), (5), the finite expansion of (15) and ordinary Taylor estimates for the finitely many logarithms. Their base arguments tend to infinity, and \(\lambda=O(v)\). Products cost \(O(x^{D_{\mathrm{pol}}})\), while all earlier inputs are \(O(v)\) and the normalized jets are bounded. The finitely many retained terms of weight greater than \(-n\) cost at most \(O(x^{-1}v^C)\) after normalization. The same bound covers (19) and the replacement of \(a_i\), since \(\lambda(x)=v+\lambda(v)+O(x^{-1})\). No estimate in the formal inverse coordinates was used.

Apply the induction hypothesis, or the preliminary case for \(h=0\), to numerator and denominator. Their ratio has a leading monomial at \(v\), bounded below in magnitude by some inverse power of \(v\), and hence dominates the error. Returning to \(x\) as after (19) proves (14) and completes the induction.

\textbf{Proof of Theorem~8.6.} Move the latest time to \(t\) by an integer shift. Replace the current \(Y(t)\) by \(x+\lambda(x)\) and its logarithms by the corresponding logarithms of this sum. These replacements preserve formal nonvanishing in (18), since the unlogged current value is the only original input, if included, replaced by \(x+\lambda\) and the raw variables \(x,\lambda\) do not otherwise occur in the input polynomial. Their evaluation errors are \(O(e^{-x})\) by (4), up to a fixed polynomial factor in products. The auxiliary assertion gives a leading equivalent (14) dominating this error. Thus the original list is algebraically independent. Use the rational-power comparison of Lemma~8.5 and the continuous-branch argument at the end of \S{}8.1, then undo the integer shift. This gives (7) and all four exclusions.~\(\square\)

\section{Ratios and speeds in a restricted language}

Assume throughout this section that \(A,B\) are real analytic. We allow all distinct real \(p,q\) of \S{}1. Let \(\mathcal M_0\) be the two-sorted reduct with a sufficiently late time ray carrying order, unit shift and \(T\) as partial maps, the real exponential field \(K\), and the map \(Y\) between the sorts. General addition of times, the integer predicate and the full graph of \(H\) are omitted. Parameters are allowed.

We use two external structures. For a sufficiently large \(a_0\) let \[
 \Phi_A(x,u)=A^{-1}(A(x)+u),\qquad
 \mathcal U_A=(\mathbb R_{\mathrm{an},\exp},\Phi_A|_{[a_0,\infty)\times[0,1]}),
 \qquad \mathcal N=(\mathbb R_{\mathrm{an},\exp},A|_{[a_0,\infty)}).
\] \cite[Theorem~3.1]{G10} applied to \(E_p\) gives o-minimality and exponential boundedness of \(\mathcal U_A\). Here exponential boundedness means that every definable unary function on a tail is eventually bounded in absolute value by some fixed iterate of \(\exp\). The larger structure \(\mathcal N\) is o-minimal as well. Indeed \(\mathcal U_A\) defines \(A'\) by the right derivative in time at zero, and its o-minimal Pfaffian closure \cite{Sp} defines \(A\) as a primitive, as in \cite[Corollary~5.2]{G10}. No exponential bound for \(\mathcal N\) is used or possible, since it defines \(A^{-1}(2A(x))\) on a tail.

\statement{Proposition~9.1.} Every time-to-field function definable on a tail in \(\mathcal M_0\) has the external form \(F=\varphi\circ X\) with \(\varphi\) definable in \(\mathcal U_A\). More generally, suppose an \(\mathcal M\)-definable \(F\) which is not eventually constant has this form with \(\varphi\) definable in \(\mathcal N\). If \(F\) has a finite limit subtract it to form \(E\) and otherwise put \(E=F\). Then \[
 \rho=\lim_{t\to\infty}|E(t+1)/E(t)|
\] exists in \([0,\infty]\). If \(\rho\) is zero or infinite, \(F(n)\) has range of Assouad dimension zero and cannot witness the block or derivative test. If \(0<\rho<\infty\), then \(\mathsf M\) holds.

\par\addvspace{4pt}\noindent\emph{Proof.} Externally change only the time coordinate to \(x=X(t)\). The unit shift becomes \(E_q\) and \(T\) becomes translation by \(\delta=q-p\). To treat \(Y\), put \(f(x)=Y(B(x))\). The exact formula of \S{}6.2 gives \[
 f(x)=-\log\Upsilon(\mathcal D(x)),\qquad
 \Upsilon(h)=|H'(a+h)-H'(a)|,\qquad
 \mathcal D(x)=|A(E_q(x))-A(E_p(x))|.
\] The outer function \(\Upsilon\) is definable near zero by restricted analyticity. Write \(l(x)=\min(E_p(x),E_q(x))\) and \(r(x)=\max(E_p(x),E_q(x))\). Since \(\mathcal D(x)\to0\) by \S{}6.2, it is eventually the unique \(u\in[0,1]\) such that \[
 \Phi_A(l(x),u)=r(x).
 \tag{20}
\] Thus \(f\) is definable in \(\mathcal U_A\). This interprets every named map, including its domain on the chosen rays. The interpretation therefore survives quantification.

By o-minimal monotonicity, \(\varphi\) has an extended limit and the centered function is eventually nonzero with fixed sign. Writing \(E=\psi\circ X\), the ratio is given by \(|\psi(E_q(x))/\psi(x)|\) and thus has an extended limit. Lemma~6.1 proves the first case. In the second case the definable field sequence \(\log_K|E(n)|\) has increments tending to \(\log\rho\). Its absolute value tends to infinity even for \(\rho=1\), since \(|E|\) tends to zero or infinity by centering and monotonicity. After a fixed sign choice it tends to positive infinity with bounded upward steps. Apply Theorem~2.2 on blocks with a fixed start and increasing endpoints.~\(\square\)

The second case supplies a \textbf{transformed} witness. A finite positive ratio need not make the original samples pass the block test. Under \(\mathsf M\), the full structure defines \(\iota\circ H\) with \(\varphi=A\) and ratio one, since \(A(E_q(x))-A(x)\to1\). This conditional computation illustrates the larger comparison class.

\subsection{Speed in the Abel coordinate}

\statement{Theorem~9.2.} For a non-eventually-constant \(F\) in the more general class of Proposition~9.1, form \(E\) as there. Put \(\widehat F=|E|\) if unbounded and \(\widehat F=1/|E|\) otherwise. Define \[
 \Theta=Y^{-1}\circ\widehat F,\qquad
 \Lambda=H\circ\Theta\circ H^{-1},\qquad
 r_F=\lim_{s\to\infty}(\Lambda(s+1)-\Lambda(s)).
\] This speed exists in \([0,\infty]\). If \(\mathsf M\) fails, then \[
 r_F\in\mathbb Q_{>0},\qquad \Lambda(s)=r_Fs+b_0+o(1) \tag{21}
\] for some real \(b_0\). Thus zero, infinite or irrational speed suffices for \(\mathsf M\). Conversely, if \(\mathsf M\) holds, this general class contains a germ of speed zero.

\par\addvspace{4pt}\noindent\emph{Proof.} By monotonicity \(\widehat F\) is eventually continuous, strictly increasing and unbounded. Both time maps are definable in \(\mathcal M\). Externally, writing \(\widehat F=\widehat\varphi\circ X\) and \(f=Y\circ B\), we have \[
 \Lambda=A\circ f^{-1}\circ\widehat\varphi\circ A^{-1}.
\] This is \(\mathcal N\)-definable by Proposition~9.1. Thus the increment has an extended limit. The same argument applies to increments of any fixed positive length.

Speed zero gives an unbounded increasing time sequence \(\Lambda(n)\) with vanishing increments, so \cite[Theorem 11(iii)]{G2} gives \(\mathsf M\). At infinite speed, increments over \(1/k\) tend to infinity for each positive integer \(k\), by summing \(k\) such increments. Hence \(\Lambda^{-1}(n+1)-\Lambda^{-1}(n)\to0\) by monotonicity, with the same consequence.

At finite positive speed the second differences of \(\Lambda(n)\) tend to zero. If \(\mathsf M\) fails, no definable set dense in a time interval admits a definable ordering of type \(\omega\) \cite[Proposition~1.2]{G}. This is the hypothesis used in \cite[Theorem 11]{G2}. By \cite[Proposition 8]{G2} the sequence is \(rn+b_0+o(1)\) for rational \(r\), necessarily \(r_F\). The external function \(\Lambda(s)-rs\) has an extended limit by o-minimality, fixed by its integer subsequence. This proves (21).

If \(0<\rho<\infty\) then \(\log\widehat F(t)=O(t)\) by bounded unit increments and monotonicity. By \S{}6.1, \(X(u+1)/X(u)\to\infty\) and \(Y\sim X\), so \(\log Y(u)/u\to\infty\) by summing the diverging unit increments of \(\log Y\), hence \(\Theta(t)=o(t)\). Since \(H(t)=t+O(1)\), \(\Lambda(s)=o(s)\), forcing speed zero by averaging the increments. Under \(\mathsf M\) take \(F=\iota\circ H\) as above.~\(\square\)

\textbf{Attainment of speeds.} Every \(r\in\mathbb Q_{>0}\) occurs in this larger class. On a tail put \(F=Y\circ H^{-1}\circ(rH)\). Rational scaling on the time line is definable using addition. Externally \(F=\varphi\circ X\) with \(\varphi=f\circ A^{-1}\circ(rA)\), where \(f=Y\circ B\) is definable in \(\mathcal U_A\) by (20), hence in \(\mathcal N\). Since \(F\to+\infty\), the normalization leaves \(F\) unchanged and \(\Lambda(s)=rs\).

For comparison, a function in this class satisfying (7) after centering has speed one. Indeed \(\log\widehat F(t)\sim|\gamma|X(t+j)\). For every fixed \(\epsilon>0\), the logarithms of \(Y(t+j+1\pm\epsilon)\) bracket this quantity by \S{}6.1. Hence \(\Theta(t)=t+j+1+o(1)\), and periodicity and uniform continuity of the drift give \(\Lambda(s)=s+j+1+o(1)\).

\subsection{The restricted language has only unit speed}

\statement{Corollary~9.3.} Transport \(\mathcal M_0\) by \(y=Y(t)\) to the real exponential field with two additional partial maps \[
 \sigma(y)=Y(Y^{-1}(y)+1),\qquad \tau=Y\circ T\circ Y^{-1}.
\] Call this structure \(\mathcal R\). It is o-minimal and exponentially bounded. For each nonconstant germ from \(\mathcal M_0\) the centered ratio in Proposition~9.1 is either zero or infinity. In particular all the exclusions of \S{}6 apply to every such \(F=J\circ Y\) with \(J\) definable in \(\mathcal R\).

\par\addvspace{4pt}\noindent\emph{Proof.} In the original field coordinates the two extra maps are \(f\circ E_q\circ f^{-1}\) and \(f\circ(x\mapsto x+\delta)\circ f^{-1}\). Hence \(\mathcal R\) is a reduct of \(\mathcal U_A\) by (20). For \(F\) as stated, \(\widehat\varphi\) from the proof of Theorem~9.2 is \(\mathcal U_A\)-definable and strictly increasing to infinity on a tail. If \(\rho\) were finite and positive, \(\widehat\varphi(E_q^{\circ j}(x))=O_j(\widehat\varphi(x))\) for every fixed \(j\). Then \(\widehat\varphi^{-1}(\widehat\varphi(x)^2)\) would exceed every fixed iterate of \(E_q\) and therefore of \(\exp\), a contradiction. This comparison uses \(E_q\) even though the coordinate defining \(\mathcal U_A\) belongs to \(E_p\).

Lemma~6.1 now gives the block and dimension exclusions, and \S{}4 gives the derivative exclusion. If \(F\to+\infty\), apply the same argument to \(\ell_2\circ F\), still definable in \(\mathcal M_0\). The proof of Theorem~3.1 then gives the growth exclusion. Eventually constant germs are excluded directly.~\(\square\)

\statement{Proposition~9.4.} For every nonconstant germ \(F\) in \(\mathcal M_0\), with the normalization of Theorem~9.2, one has \[
 r_F=1,\qquad \Lambda(s)=s+b_F+\varepsilon_F(s),\qquad \varepsilon_F(s)\to0.
\] Either \(\varepsilon_F'\) is eventually zero or \(\varepsilon_F'(s+1)/\varepsilon_F'(s)\to0\). In particular every nonempty definable family of such germs has the single speed \(1\). These conclusions do not depend on the truth of \(\mathsf M\).

\par\addvspace{4pt}\noindent\emph{Proof.} The map \(h=f^{-1}\circ\widehat\varphi\) is \(\mathcal U_A\)-definable and eventually strictly increasing to infinity. As \(\Lambda=A\circ h\circ A^{-1}\), \cite[Corollary~3.2]{G10} with \(A\) in place of \(B\) gives all the assertions.~\(\square\)

The zero-speed construction in Theorem~9.2 is conditional on \(\mathsf M\) and therefore has no instance under the hypotheses of Corollary~12.1. The two classes differ in that (20) uses only a vanishing difference of values of \(A\), whereas the larger class can use \(A\) itself.

\statement{Corollary~9.5 (interleaved words).} Under the analytic assumptions of \S{}9 let \(W_i\) be any finite words in unit shifts, \(T\) and their partial inverses, considered on sufficiently late rays. The four exclusions of \S{}6 apply to every continuous germ algebraic over the field generated over \(\mathbb R\) by finitely many \(\ell_{k_i}(Y(W_i(t)))\).

\par\addvspace{4pt}\noindent\emph{Proof.} All these generators are definable in \(\mathcal M_0\). Transport the polynomial relation by \(Y\) to \(\mathcal R\), clearing denominators on a tail. By o-minimality, after trimming the tail the leading coefficient is nonzero, the number of distinct real roots is constant, and the ordered root functions are continuous and definable. A continuous choice of a root has locally constant index in this list, hence constant index on the connected tail. Apply Corollary~9.3, including the constant case.~\(\square\)

This extension to arbitrary order of composition concerns exclusion only. Theorem~8.6 also proves algebraic independence and a precise leading scale under smooth hypotheses for its specified order of operations.

\section{Comparison structures with discrete samples}

Here a numerical integer is an element of the field in its usual coordinates. Naming integer times need not name the numerical integers. We specify each language separately. In particular, \cite[Proposition 4 and Corollary 10]{G3} do not give an unconditional definition of the exact clock \(X\) from the original transition. In the first comparison we explicitly supply it.

Recall that an expansion of the real line is \textbf{d-minimal} if in every model of its theory each unary definable set has interior or is a finite union of discrete sets \cite[p. 1]{Mi06}. Equivalently, on the real line the number of discrete sets needed for the fibers with empty interior is bounded in each definable family \cite[Proposition 1]{Mi06}. In particular, a countable definable set cannot be dense in an interval. Indeed each discrete subset of the line is nowhere dense. For expansions of the real field, Farris and Hieronymi \cite{FH} show that this uniformity follows already from the unary condition in the given structure. For the expansion of the ordered additive group in \S{}12 we use \cite[Theorem~1.1]{G11} directly.

\statement{Proposition~10.1.} The following field structures are d-minimal. In each case one may name every subset of every finite Cartesian power of the indicated sample set.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Transport a time ray with order, unit shift, \(T\) and the exact clock \(X\) into \(\mathbb R_{\mathrm{an},\exp}\) by \(X\). Take the samples \(X(n)\) at all sufficiently late integer times.
\item
  Take \(Y(s_i)\) for an increasing sequence tending to infinity over \(\mathbb R_{\mathrm{an}}\) if the gaps are bounded below by a positive constant, or over \(\mathbb R_{\mathrm{an},\exp}\) if the gaps tend to infinity.
\item
  In the setting of \S{}9, take \(\mathcal R\) with samples \(Y(n)\) at all sufficiently late integer times.
\end{enumerate}

The first two cases use the standing assumptions of \S{}1 and require only \(C^2\) regularity. In case 2 only the sample set and its relations are added to the indicated field.

\par\addvspace{4pt}\noindent\emph{Proof.} We use polynomial boundedness of \(\mathbb R_{\mathrm{an}}\) and exponential boundedness of \(\mathbb R_{\mathrm{an},\exp}\) \cite[\S{}4.2(I) and the diagram on p. 49]{vdD}. For the latter bound one can also take the reduct in \cite[Theorem~3.1]{G10} for the explicit coordinate with parameter \(e-1\) in \cite[\S{}1]{G10}.

In case 1 the two time maps become \(E_q\) and translation by \(\delta\). Apply \cite[Theorem~4.1]{G10} with \(\sigma=E_q\), since \(E_q^{\circ2}>\exp\) eventually. In case 3 Corollary~9.3 supplies the exponential bound and the samples are iterates of \(\sigma\) from that corollary, with \(\sigma^{\circ2}>\exp\) by (1). Apply \cite[Theorem~4.1]{G10} again.

The d-minimality conclusions in cases 1 and 3, including arbitrary relations on the orbit, also follow from Miller and Tyne \cite[Corollary 5, p. 97]{MT}. Indeed the orbit increases to infinity. Since \(\sigma^{\circ2}>\exp\) eventually, exponential boundedness makes the iterates of \(\sigma\) cofinal among definable unary germs, giving the required \(\sigma\)-boundedness. In these two cases \cite[Theorem~4.1]{G10} also gives a sharp bound for sampled images. Write \(\Omega\) for the orbit and take any \(d\ge1\) and any total \(F:\mathbb R^d\to\mathbb R\) definable in the base before the orbit predicates are added. Then \[
 \big(\overline{F(\Omega^d)}\big)^{(d+1)}=\varnothing,
\] where each step takes the set of accumulation points. The number \(d+1\) is optimal \cite[Theorem~4.1]{G10}. For general definable families in the expansion the number of discrete sets needed for unary fibers with empty interior may depend on the family.

For case 2 put \(y_i=Y(s_i)\). With gap at least \(\eta>0\), \S{}6.1 gives \(\log Y(s+\eta)/\log Y(s)\to\infty\), hence \(y_i^k/y_{i+1}\to0\) for every fixed positive integer \(k\). With divergent gaps, \(y_{i+1}>\exp^{\circ(k+1)}(y_i)\) eventually for each \(k\) by (1). In each base structure \(h(y_i)/y_{i+1}\to0\) for every definable unary \(h\). Apply the fast-sequence theorem \cite{FM}, or directly \cite[Remark 4.2]{G10}.~\(\square\)

None of these structures defines the numerical integers, since this would give a countable dense set of rationals, impossible in a d-minimal structure. Every definable real image of a finite power of the sample set has Assouad dimension zero by the closed-graph argument of Proposition~2.5. In cases 1 and 3 even multiplication on the original time ray is impossible in the specified language. Otherwise \(t\) satisfying \(nt=m\) for two sufficiently late integer times would form a countable dense subset of the ray, still countable and dense after transport.

\subsection{What changes when time addition is included}

\statement{Proposition~10.2.} On a sufficiently late positive ray adjoin the transported addition \[
 C(y,y')=Y(Y^{-1}(y)+Y^{-1}(y'))
\] to the field structure of \S{}9. The resulting structure is never exponentially bounded, even without naming the integer samples.

\par\addvspace{4pt}\noindent\emph{Proof.} The definable diagonal satisfies \(C(Y(t),Y(t))=Y(2t)\). For every fixed \(k\ge1\) and \(t>2k\) sufficiently large, (1) gives \[
 \exp^{\circ k}(Y(t))<Y(t+2k)<Y(2t).
\] This also rules out cofinality of the iterates of \(\sigma\) by direct comparison with \(Y(t+k)\).~\(\square\)

The proof only uses (1). In particular the boundedness argument in case 3 cannot be transferred to variable time addition. This gives no conclusion about o-minimality or about multiplication in the enlarged language.

\section{Extrema and crossings on a fixed window}

Return to the assumptions of \S{}1. Put \(w(s)=\exp(-X(s))\). We first derive a uniform estimate on every fixed compact interval of phases. There is a continuous positive one-periodic function \(\omega_0\) with \[
 H'(n+u)=\omega_0(u)\exp\{-\delta w(n+u)(1+o(1))\}. \tag{22}
\] Indeed for \(x=X(t)\) differentiation of the Abel identities gives \[
 \log H'(t+1)-\log H'(t)
 =\log A'(e^x-q)-\log A'(e^x-p)
 =\delta e^{-x}(1+o(1)).
\] Here the order-one argument in (5) uses only \(C^2\). Since \(w(t+1)/w(t)\to0\), summation gives a uniformly convergent series of increments on each compact phase interval, with tail asymptotic to its first term. Exponentiating its limiting log profile gives (22). Periodicity follows by reindexing. Integrating the uniform derivative limit and using \(H(n+u)-n\to u+P(u)\) also gives \(\omega_0=1+P'\).

\statement{Proposition~11.1.} Fix \(J=[\theta_0,\theta_0+1]\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For the minimum or maximum of \(H'(n+u)\) on \(J\), subtract the corresponding extremum of \(\omega_0\) and call the result \(e_n\). Then \(e_n\) has eventual fixed nonzero sign and \(|e_{n+1}/e_n|\to0\).
\item
  Suppose a positive level \(\ell\) has a first root \(u_0\) of \(\omega_0(u)=\ell\) on \(J\), with \(u_0\) interior and \((\log \omega_0)'(u_0)\ne0\) existing. The first root \(u_n\) of \(H'(n+u)=\ell\) on \(J\) exists for large \(n\) and satisfies \[
   u_n-u_0\sim\frac{\delta}{(\log \omega_0)'(u_0)}\,w(n+u_0). \tag{23}
  \] The same sign and ratio conclusions apply to \(e_n=H'(a+u_n-u_0)-H'(a)\), where \(a\) is the base point of \S{}1 with \(H''(a)\ne0\).
\end{enumerate}

In both cases the centered samples, their reciprocals and their translates by constants have range of Assouad dimension zero. They cannot witness the block test. Any field function giving these samples at \(Y(n)\) fails the derivative and growth tests as well.

\par\addvspace{4pt}\noindent\emph{Proof.} By (22) the perturbation has sign \(-\operatorname{sgn}\delta\) and magnitude between fixed positive multiples of \(w(n+u)\) uniformly. If the perturbation lowers a minimum or raises a maximum, evaluate at an extremizing phase \(u_*<\theta_0+1\) of \(\omega_0\). This is possible by periodicity, even for an endpoint extremum. For some \(c_1,c_2>0\), \[
 c_1w(n+u_*)\le |e_n|\le c_2w(n+\theta_0).
\] If the perturbation raises a minimum or lowers a maximum, take an extremizer \(u_*>\theta_0\) instead. Then \[
 c_1w(n+\theta_0+1)\le |e_n|\le c_2w(n+u_*).
\] In either pair the times in the upper bound at \(n+1\) and the lower bound at \(n\) are separated by a fixed positive gap. Section~6.1 gives the ratio assertion.

In the crossing case the sign change at \(u_0\) gives a nearby root by uniform convergence. Compact intervals to its left bounded away from it contain no roots eventually. Thus \(u_n\to u_0\), and differentiability at that point and (22) give \[
 (\log \omega_0)'(u_0)(u_n-u_0)=\delta w(n+u_n)(1+o(1)).
\] To replace the moving phase, note that \(X'=O(X^2)\) since \(X'=1/B'(X)\) and \(-\log B'(x)=O(\log x)\) with leading ratio one to \(\log x\) by the order-one argument of (5) for \(B\) and integration. Hence \(1/X\) is Lipschitz on a tail. The reciprocal values at the two times differ by \(O(e^{-X(n+u_n)})\). This first gives a ratio tending to one for the two \(X\) values and then a difference tending to zero. This proves (23). Finally \(H''(a)\ne0\) gives the asserted sample estimate by differentiation.

The extrema and least roots are definable by order quantification, with slopes read in \(K\) and the limiting constants allowed as parameters. Lemma~6.1 applies to both the errors and reciprocals. The only additional growth check concerns samples tending to positive infinity. Their double logarithms are bounded between \(\log X(n+u_{\mathrm{lo}})+o(1)\) and \(\log X(n+u_{\mathrm{hi}})+o(1)\) with \(u_{\mathrm{hi}}-u_{\mathrm{lo}}<1\) by the same bounds, or with both phases equal to \(u_0\) in (23). Consecutive ratios therefore tend to infinity by \S{}6.1. Apply Lemma~6.1 and the implications of \S{}\S{}3--4.~\(\square\)

The interior condition for the first crossing matters. If the limiting first root is at the left endpoint, a perturbation may move that crossing outside the chosen window. The extremum argument has no such restriction.

\subsection{Finite-order contacts and endpoints}

\statement{Proposition~11.2.} Fix \(\ell>0\) and the closed window \(J\) of Proposition~11.1. Suppose the zero set of \(\log\omega_0-\log\ell\) in \(J\) is finite and, at each zero \(r\), there are an integer \(d_r\ge1\) and a nonzero real \(c_r\) with \[
 \log\omega_0(u)-\log\ell=c_r(u-r)^{d_r}+o(|u-r|^{d_r}).
\] Form the finite list of pairs \((r,z)\) with \(z\) real, \(c_r z^{d_r}=\delta\) and \(r+\epsilon z\in J\) for all sufficiently small \(\epsilon>0\). If the list is empty, \(H'(n+u)=\ell\) has no solution in \(J\) for all large \(n\). Otherwise its least solution satisfies \[
 u_n-r\sim z\exp\{-X(n+r)/d_r\} \tag{24}
\] for the lexicographically first pair. The sample exclusions of Proposition~11.1 hold with \(e_n=H'(a+u_n-r)-H'(a)\). Under the analytic hypotheses of \cite[\S{}1]{G8} these alternatives apply to \textbf{every fixed} positive level.

\par\addvspace{4pt}\noindent\emph{Proof.} By compactness and (22), any subsequential limit of roots is a zero \(r\) of the limiting equation. Along such a subsequence, writing \(u\) for the moving root, we have \[
 c_r(u-r)^{d_r}=\delta e^{-X(n+u)}(1+o(1)).
\] In particular \(|u-r|=O(e^{-X(n+u)/d_r})\). The Lipschitz bound on \(1/X\) first gives \(X(n+r)/X(n+u)\to1\) and then \(X(n+r)-X(n+u)\to0\), since \(y^2e^{-y/d_r}\to0\). Thus each normalized displacement approaches the set of eligible real roots for that \(r\).

Conversely, put \(\epsilon_n=e^{-X(n+r)/d_r}\) and set \(u=r+z'\epsilon_n\). For bounded \(z'\) inside the window the same reciprocal estimate, now starting at \(r\), gives \(X(n+u)-X(n+r)=o(1)\) uniformly. Hence \[
 \frac{\log H'(n+r+z'\epsilon_n)-\log\ell}{\epsilon_n^{d_r}}
   =c_r(z')^{d_r}-\delta+o(1).
\] Every eligible \(z\) is a simple nonzero root of this polynomial. A small interval around it lies on the admissible side of the endpoint if necessary. Opposite signs at the ends give a root for every large \(n\). Combining the two arguments proves the empty-list assertion and (24), without assuming uniqueness near a limiting root.

Since \(H''(a)\ne0\), the sample error is asymptotic to \(H''(a)z\epsilon_n\). Its absolute successive ratio tends to zero, and the double logarithm of its absolute reciprocal equals \(\log X(n+r)-\log d_r+o(1)\). The proof of Proposition~11.1 applies.

Finally \(\omega_0=1+P'\). A flat zero of \(\omega_0-\ell\) would make \(P(u)-(\ell-1)u\) flat after subtracting its value at that zero. By the local quasianalyticity of \cite[Theorem 1]{G8} this function would be constant on a neighborhood and hence on the connected line by continuation. Periodicity would force \(P\) constant. Accumulating zeros likewise imply a flat zero by repeated Rolle arguments, including at the endpoints since the functions extend across them. The finite orders for \(\omega_0-\ell\) persist after taking the logarithm.~\(\square\)

\section{Consequences and scope}

\statement{Corollary~12.1.} Assume \(A,B\) are analytic on a neighborhood of the closure of a common invariant right ray with finite endpoint and have positive derivatives on the open ray. In the original structure of \S{}1 the following hold.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Every definable field sequence in Corollary~2.3 has its own positive lower bound on the normalized largest step over all positive-gain blocks.
\item
  The range of every such sequence has Assouad dimension zero.
\item
  Every germ in the comparison class of Theorem~9.2 has positive rational speed after the normalization there and its displacement from the corresponding affine map tends to zero.
\end{enumerate}

\par\addvspace{4pt}\noindent\emph{Proof.} The transition, as a partial graph on the image ray, is the one in \cite[Theorem~1.1]{G11}. Thus \(\mathsf M\) fails. Apply Corollary~2.3, Proposition~2.5 and Theorem~9.2 respectively. If only a later tail is named, this is a reduct, so nondefinability persists.~\(\square\)

The rationality conclusion is sharp by the construction after Theorem~9.2. Proposition~9.4 gives unit speed in a smaller language. We now strengthen the first conclusion and give two direct ways to see how it fails in the smooth setting.

\subsection{One bound for a definable family}

\statement{Theorem~12.2.} Under the assumptions of Corollary~12.1 let \(\mathcal M^\natural\) be the expansion by all restricted analytic functions and all relations on the time integers as in \cite[Theorem~1.1]{G11}. For every \(\mathcal M^\natural\)-definable family \((b^{(s)})_{s\in I}\) of \(K\)-valued sequences on the time integers \(j\ge N\), there is \(\kappa>0\) such that \[
 h_{b^{(s)}}(m,n)\ge\kappa\,g_{b^{(s)}}(m,n) \tag{25}
\] for every \(s\in I\) and every positive-gain block \([m,n]\).

\par\addvspace{4pt}\noindent\emph{Proof.} By \cite[Theorem~1.1]{G11} this expansion is d-minimal. We give the elementary selection argument we need. For the stronger definable choice theorem see \cite{Mi06}.

In a definable family of nonempty subsets of the real line one can uniformly specify a nonempty countable subset of each fiber. Retain the whole fiber if its interior is empty, since it is a finite union of discrete sets. Otherwise take one point in each component of its interior. Use the midpoint for a bounded interval, the finite endpoint moved one unit inward for a ray, and zero for the line. The component relation is definable by testing the interval between two points, and the endpoints are definable when finite. There are only countably many disjoint open intervals. The same assertion for sets of tuples follows by applying the construction to the first projection and inductively to the remaining fibers over the retained points. For interpreted parameters apply it to real representatives and take their images.

If (25) fails, for each sufficiently late time integer \(j\) there is a nonempty definable set of triples \((s,m,n)\) with positive gain and \[
 Q_{b^{(s)}}(m,n)<1/Y(j).
\] These sets form a definable family. The preceding construction gives nonempty countable subsets uniformly in \(j\). Their union is definable and countable. For its triples take all the field values \[
 \frac{b^{(s)}_k-b^{(s)}_m}{b^{(s)}_n-b^{(s)}_m},
 \qquad m\le k\le n,\quad k\text{ a time integer}.
\] This countable definable set is dense in \((0,1)_K\) by (2), since \(Y(j)\to\infty\). Choose \(c_0\in K\) with \(c_0+[0,1]_K\) in the range of the tail homeomorphism \(Y\). The map \(x\mapsto Y^{-1}(c_0+x)\) sends the part in \((0,1)_K\) to a countable definable set dense in a time interval. This contradicts d-minimality.~\(\square\)

The restriction to one family is essential. For each \textbf{fixed} positive integer \(D\), use finitely many cases to prescribe \(b_{N+i}=i_K\) for \(0\le i<D\) and \(b_j=D_K\) thereafter. The ratio on \([N,N+D]\) is \(1/D\). This construction uses only fixed field numerals. It gives no joint definition with \(D\) varying over the time integers.

\subsection{Two smooth witnesses}

For the example of \cite[Proposition~5.2]{G11} the relation \(n\mapsto1/n\) on a time tail is definable already by inverting a branch of the periodic drift. Indeed the proof there gives a strictly monotone displacement \(\eta\) and \(P(u)=\eta(1/u)\) for small \(u>0\). The integers and the limiting drift are definable by \S{}1 and an integer limit. Thus \(\eta=(\mathrm{id}+P)^{-1}\circ H-\mathrm{id}\) is definable, and \(P(u)=\eta(n)\) singles out \(1/n\) on a fixed small right interval. With \(a,c\) from \S{}1 this defines \[
 b_n=-\log_K|H'(a+1/n)-H'(a)|=\log n-\log c+o(1).
\] The asymptotic equality is external. On \([m,2m]\) the gain tends to \(\log 2\) and the largest step tends to zero, since the error is uniformly small on the tail starting at \(m\). Theorem~2.2 now gives \(\mathsf M\) directly, without first identifying time integers with field numerals.

There is a second witness using only the least crossing in a fixed window. It exhibits the role of finite order in Proposition~11.2.

\statement{Proposition~12.3 (isolated flat contact).} There are smooth pairs as in \S{}1 such that the limiting level set \(\{u\in[0,1]:\omega_0(u)=1\}\) is finite with a flat contact at \(0\), and the least solution \(u_n\) of \(H'(n+u)=1\) in \([0,1]\) satisfies \[
 \frac1{n+1}<u_n<\frac1n \qquad(n\text{ sufficiently large}). \tag{26}
\] The field sequence \(1/|H'(a+u_n)-H'(a)|\) passes the block test and has range of Assouad dimension one. The same crossing and sample conclusions hold for the cutoff in \cite[Proposition~5.2]{G11}, where the limiting level set contains an interval.

\par\addvspace{4pt}\noindent\emph{Proof.} Start with the analytic \(B\) and smooth conjugacy \(g\circ E_q=E_p\circ g\) of \cite[\S{}2, (1a)--(1c)]{G11}. As in the proof of \cite[Proposition~5.2]{G11} put \[
 \eta(t)=B(g^{-1}(X(t)))-t,\qquad f(u)=\eta(1/u)\quad(u>0\text{ small}).
\] That proof gives a smooth flat extension of \(f\) by zero at \(0\). Apply the derivation of (22) to the Abel coordinate \(B\circ g^{-1}\) for \(E_p\) and the coordinate \(B\) for \(E_q\). The resulting transition is \(t+\eta(t)\) with zero drift. The derivative calculation in \S{}11 uses only the Abel identities and the derivative bounds, so it also applies to this constant drift. Its limiting derivative is one. Hence \(\eta'(t)\sim-\delta w(t)\), with \(\delta=q-p\) as in \S{}11.

Take a smooth periodic \(P\) agreeing with \(f\) just to the right of zero, with \(P(0)=0\) and \(\|P'\|_\infty\le1/2\). Then \(A=(\mathrm{id}+P)\circ B\circ g^{-1}\) is an increasing smooth Abel coordinate with positive derivative, and \(H(t)=(\mathrm{id}+P)(t+\eta(t))\) has limiting drift \(P\). For \(u\downarrow0\), \[
 \log(1+P'(u))=\delta u^{-2}w(1/u)(1+o(1)).
\] By (22), \(\log H'(n+u)\) is this term minus \(\delta w(n+u)(1+o(1))\), with the second error uniform on the window.

Since \(B'(x)\ll1/x\), there is \(\gamma>0\) with \(X'(t)\ge\gamma X(t)\) eventually. In particular \(t^2w(t)\) is eventually decreasing and \(X\) grows at least exponentially in \(t\). For \(0<u\le1/(n+1)\), \[
 \frac{u^{-2}w(1/u)}{w(n+u)}
 \le (n+1)^2\exp\{-X(n+1)+X(n+1/(n+1))\}\longrightarrow0.
\] Indeed the difference between the two arguments of \(X\) is at least \(1/2\) and \(X'\ge\gamma X\). Thus the log derivative has sign \(-\operatorname{sgn}\delta\) on the whole initial interval, including zero. At \(u=1/n\) the ratio on the left is at least \(n^2\), and the sign reverses. Continuity and compactness prove (26).

To ensure finiteness of the limiting level set, write \(\varepsilon=\operatorname{sgn}\delta\) and \(d_0(u)=\varepsilon f'(u)>0\) for sufficiently small \(u>0\). Choose \(0<b<1/8\) small and a small \(h_0>0\). Take a smooth function \(r\) on \([0,1]\), positive on \((0,1)\), equal to \(d_0(u)\) for \(u\le b\), to \(d_0(1-u)\) for \(u\ge1-b\) and to \(h_0\) on \([2b,1-2b]\). Smooth convex cutoffs on the two intervening intervals give such an \(r\), flat at both ends. Take a fixed smooth bump \(\chi\) supported on \([1/4,3/4]\) with maximum one at \(1/2\), strictly positive derivative on \((1/4,1/2)\) and strictly negative derivative on \((1/2,3/4)\). For example, normalize \(\exp(-1/((u-1/4)(3/4-u)))\) inside its support and extend by zero. Set \[
 \lambda=\frac{\int_0^1 r}{\int_0^1 \chi},\qquad
 P(u)=\varepsilon\int_0^u (r(v)-\lambda\chi(v))\,dv .
\] We have \(\lambda>h_0\) since the plateau has length greater than \(1/2\) and \(\int \chi\le1/2\). Also \(\|r\|_\infty\) and \(\lambda\) can be made arbitrarily small by taking \(b,h_0\) small. Thus \(\|P'\|_\infty\le1/2\). The integral vanishes at \(1\) and the endpoint jets agree, giving a smooth periodic extension. Near \(0\) on the right we have \(P=f\). The only zeros of \(P'\) are the two endpoints, representing one flat phase, and two simple zeros inside the bump. Since \(\omega_0=1+P'\), this gives the asserted finite level set.

Finally, the least solution is definable by order quantification. By (26) and \(H''(a)\ne0\) the reciprocal absolute sample is \(b_n=n/c+o(n)\), where \(c=|H''(a)|\). Its gain on \([m,2m]\) is \(m/c+o(m)\) and its largest upward step is \(o(m)\), since the error is uniformly \(o(m)\) there. Thus \(Q_b(m,2m)\to0\). The packing argument of Proposition~2.5 gives dimension one without monotonicity.~\(\square\)

The examples leave open a classification of smooth drifts admitting such witnesses. Algebraic independence for general distinct word germs beyond the order of operations in \S{}8 is also a separate question.

\appendix
\section{What a profile interpolation forces}

We now use the analytic hypotheses of \cite[\S{}1]{G9}. The maps have a common invariant ray \(I=(c,\infty)\), and \(A,B\) are analytic on a neighborhood of \([c,\infty)\) with positive derivatives on \(I\). In Appendix A put \(d=p-q=-\delta\) and \(\rho(t)=H(t)-t-P(t)\). There is no upper bound on \(p\) or \(q\) here.

\textbf{Hypothesis (A).} Let \(\mathcal S\) be an o-minimal expansion of \(\mathbb R_{\mathrm{an}}\). For a sufficiently large integer \(n_0\) suppose a strictly increasing sequence \(w_k\to\infty\) and a single \(\mathcal S\)-definable \(G\) satisfy \[
 G(u,w_k)=H(n_0+k+u)-n_0-k
 \qquad(0\le u<1,\ k\ge0). \tag{A.1}
\] The sequence is external. All definability allows real parameters. Call \(\Omega=\{w_k:k\ge0\}\) sparse if every \(\mathcal S\)-definable total map \(\mathbb R^j\to\mathbb R\), \(j\ge1\), sends \(\Omega^j\) to a nowhere dense set. With sparsity, (A) would give failure of \(\mathsf M\) by \cite[Proposition~2.2]{G9}. Under (A), exponential boundedness of \(\mathcal S\) implies sparsity \cite[Proposition~2.6]{G9}. Thus \cite[Theorem~3.1 and Lemma~4.1]{G11} supply a sparse instance. We allow other realizations throughout.

Write \(n=n_0+k\), \(x_k=X(n)\), and \(D(u,w)=G(u,w)-u-P(u)\). The base defines \(P(u)=\lim_{w\to\infty}(G(u,w)-u)\) on \([0,1)\). For each fixed \(u\) the extended limit exists by o-minimality, and (A.1) determines its value. By \cite[Proposition~2.6]{G9} the base defines the exponential and a tail successor \(s\) with \(s(w_k)=w_{k+1}\). In fact the right endpoint limit of \(D(\cdot,w)\) equals \(D(0,s(w))\) on a tail by the construction there. We use repeatedly that a definable unary set containing unboundedly many samples contains a tail, and a definable unary function on a tail has an extended limit. No analogous inference is made for a nondefinable function.

\subsection{A second-order clock estimate}

\statement{Proposition~A.1.} Under (A) the function \[
 \Xi(u,w)=\log\big(-\log|D(u,s(w))|+\log|D(u,w)|+q\big)
\] is definable for all \(0\le u<1\) on one tail in \(w\). At the samples, uniformly in \(u\), with \(x=X(n+u)\), \[
 \Xi(u,w_k)=x+\left(\frac d2+o(1)\right)e^{-2x}. \tag{A.2}
\]

\par\addvspace{4pt}\noindent\emph{Proof.} Put \(t=n+u\), \(x'=E_q(x)\) and \(\eta(x)=\log(1+d e^{-x})\). Write \(V(t)=-\log|\rho(t)|\) on a tail, where \(\rho\) is nonzero by \cite[Lemma~1.1]{G9}. Since \(E_p(x+\eta)=x'\), the Abel equations give \[
 \rho(t)-\rho(t+1)=A(x)-A(x+\eta).
\] We recall the estimates in the proof of \cite[Lemma~1.1]{G9}. For \(C=A,B\), \[
 y^{-2}\ll C'(y)\ll y^{-1},\qquad
 (\log C')'(y)=O(1/y).
\] The sum of the terms from \(t+1\) on in the telescoping expansion of \(\rho(t)\), and its time derivative, are \(O(e^{-x'/2})\). Also \((\log A')'(y)=-(1+o(1))/y\) by substituting \(y=E_p(z)\) in the differentiated Abel equation. Integrating \(A'\) over the signed displacement \(\eta\) gives \[
 A(x)-A(x+\eta)=-\eta A'(x)(1+O(|\eta|/x)).
\] The tail bound is negligible even relative to \(A'(x)e^{-2x}\). Expansion of \(\log|\eta|\) therefore gives \[
 V(t)=x-\log A'(x)-\log|d|+\tfrac d2e^{-x}+o(e^{-x}).
\] Since \(x'=E_p(x)+d\), integrating the logarithmic derivative over this fixed signed displacement gives \[
 \log A'(x')=\log A'(x)-x-d e^{-x}+o(e^{-x}).
\] Consequently \(V(t+1)-V(t)+q=e^x+(d/2)e^{-x}+o(e^{-x})\). Taking a logarithm proves (A.2). All errors hold on a full real tail in \(t\), so they are uniform on the indicated sample intervals. The condition that both inner absolute values are nonzero and the outer argument is positive for \textbf{every} \(u\) is definable in \(w\). It holds at every late sample, hence on a tail.~\(\square\)

On \([x_0,x_1)\) the change \(u=B(x)-n_0\) is restricted analytic. Thus \(\Xi(B(x)-n_0,w_k)\) approximates \(E_q^{\circ k}(x)\) with the error in (A.2). A left limit supplies the endpoint. For each fixed integer \(j\ge1\) the definable expression \[
 L_q^{\circ j}\big(\Xi(u,s^{\circ j}(w))\big),\qquad L_q(y)=\log(y+q),
\] has sample error \(O(\exp(-2 E_q^{\circ j}(X(n+u))))\), since the inverse branches have derivative at most one on the relevant tail. The domain for each fixed \(j\) again contains a common tail for all phases by the sample test. No limit in the integer \(j\) is being taken inside the structure. The external limit used later in Lemma~B.4 does not by itself give a definable interpolation on the larger interval in \cite[Theorem 1]{G9}.

\subsection{Integration and the density on a fundamental interval}

\statement{Theorem~A.2.} Under (A), define on tails \[
 \lambda_*(w)=-\frac{\partial_u^+ D(0,w)}{D(0,w)},\qquad
 \Xi_0(w)=\Xi(0,w),\qquad
 \widehat\beta=(1/\lambda_*)\circ\Xi_0^{-1}.
\] Then \(\widehat\beta\) is positive and definable in \(\mathcal S\), and \[
 \frac{\widehat\beta(E_q(y))e^y}{\widehat\beta(y)}=1+O(1/y).
 \tag{A.3}
\] There is a positive continuous one-periodic \(R_*\) with \(R_*(0)=1\) such that \[
 \frac{\widehat\beta(X(n+u))}{B'(X(n+u))}\longrightarrow R_*(u)
 \quad\text{uniformly for }0\le u\le2.
 \tag{A.4}
\] In particular, both \(\int_{x_k}^{x_{k+1}}\widehat\beta\) and \(\int_{\Xi_0(w_k)}^{\Xi_0(w_{k+1})}\widehat\beta\) tend to \(L=\int_0^1 R_*(u)\,du\in(0,\infty)\).

\par\addvspace{4pt}\noindent\emph{Proof.} Existence of the right derivative and its required sign hold at the samples and hence on a tail. The definable \(\Xi_0\) tends to infinity by (A.2) and is eventually a strictly increasing continuous bijection onto a tail by o-minimality. We first need a rate at the samples. Put \(F(x)=\rho(B(x))\). Differentiating the identity for \(\rho(t)-\rho(t+1)\) in the proof of Proposition~A.1 gives \[
 \begin{aligned}
 F(x)&=-d A'(x)e^{-x}(1+O(e^{-x})),\\
 F'(x)&=d A'(x)e^{-x}(1+O(1/x)).
 \end{aligned}
\] Indeed \(A'(x+\eta)/A'(x)=1+O(e^{-x}/x)\) and \(\eta'=-d e^{-x}(1+O(e^{-x}))\). The derivative of the omitted tail is \(O(B'(x)e^{-E_q(x)/2})\). Thus \[
 \lambda_*(w_k)B'(x_k)=-F'(x_k)/F(x_k)=1+O(1/x_k).
\] With \(\widehat x_k=\Xi_0(w_k)\) we have \(\widehat\beta(\widehat x_k)=B'(x_k)(1+O(1/x_k))\). Since \(\widehat x_k\sim x_k\), comparison with fixed multiples of \(y^{-2}\) and \(y^{-1}\) transfers to the whole tail by o-minimality. Hence \[
 y^{-2}\ll\widehat\beta(y)\ll y^{-1},\qquad
 |(\log\widehat\beta)'(y)|=O(1/y).
\] For the last estimate restrict to a \(C^1\) tail. The definable function \(y(\log\widehat\beta)'(y)\) has an extended limit. Either infinite limit would contradict \(\log\widehat\beta(y)=O(\log y)\) by integration.

We can now move the evaluation point back to \(x_k\) using (A.2) and the logarithmic derivative bound. We get \(\widehat\beta(x_k)/B'(x_k)=1+O(1/x_k)\). The identity \(B'(x_{k+1})e^{x_k}=B'(x_k)\) proves (A.3) at \(x_k\). For a fixed sufficiently large constant the inequality in (A.3) is definable in \(y\), even though \(B'\) need not be. This proves it on a tail.

Let \(R_k(u)\) denote the left side of (A.4). Then \[
 R_{k+1}(u)/R_k(u)=1+O(1/X(n+u))=1+O(1/x_k).
\] The series \(\sum_k1/x_k\) converges since \(x_{k+1}=E_q(x_k)>2x_k\) eventually. Thus the logarithms converge uniformly by the Cauchy criterion starting with a continuous function on the compact interval. Exponentiating gives a positive continuous limit. The identity \(R_k(1+u)=R_{k+1}(u)\) gives periodicity, and the sample estimate gives the value at zero. Substitution \(y=X(n+u)\) now proves the first integral limit. Moving the endpoints by (A.2) changes the integral by \(o(1)\) using the upper bound on \(\widehat\beta\).~\(\square\)

\statement{Corollary~A.3.} If \(\Omega\) is sparse, no \(\mathcal S\)-definable \(f\) satisfies \(f'\sim\widehat\beta\). In particular the base fails closure under asymptotic integration. With or without sparsity its Pfaffian closure is not exponentially bounded.

\par\addvspace{4pt}\noindent\emph{Proof.} For such an \(f\) the consecutive differences at \(\widehat x_k\) tend to \(L>0\) by Theorem~A.2, whence \(f(\widehat x_k)\sim Lk\). For every \(a>0\), taking indices \(\lfloor ak\rfloor\) and \(k\) gives ratios tending to \(a\). The ratio map on \(\Omega^2\) uses \(f\circ\Xi_0\) and can be extended by zero off its domain. This contradicts sparsity.

The o-minimal Pfaffian closure \cite{Sp} contains a primitive \(b\) of \(\widehat\beta\) on a tail. Its graph is a Rolle leaf of \(dz-\widehat\beta(y)\,dy=0\) on a tail strip, by applying Rolle's theorem to \(z-b(y)\) along paths. This primitive is increasing and unbounded, and \(b(E_q(y))-b(y)\to L\) by the sample limit at \(x_k\) and unary o-minimality in the closure. For each fixed \(j\) we obtain \(b(E_q^{\circ j}(y))<2b(y)\) eventually. Thus \(b^{-1}(2b(y))\) dominates every fixed iterate of \(E_q\) and hence of \(\exp\), since \(E_q^{\circ2}>\exp\) on a forward invariant tail.~\(\square\)

The conclusion about growth concerns the closure. The base in \cite[Theorem~3.1]{G11} is exponentially bounded. Compare \cite[Proposition~3.3(2)--(3)]{G9} and \cite[Corollary~5.2]{G10}. Here the input is an interpolation of the unit profiles, with no assumption that the base defines the bounded shifts of an Abel coordinate. The conflict with an unrestricted assertion in the literature that exponential boundedness passes to the Pfaffian closure is discussed in \cite[\S{}5.2]{G10}.

\subsection{Smoothness of the limiting density}

\statement{Proposition~A.4.} Under (A), both \(P\) and \(R_*\) are \(C^\infty\) on \(\mathbb R\). For \(h=\widehat\beta\) and any primitive \(b\) of \(h\) on a tail, \[
 \begin{aligned}
 h(x)&=R_*(B(x))B'(x)(1+O(1/x)),\\
 b(x)&=\int_0^{B(x)}R_*(u)\,du+C_0+O(1/x)
 \end{aligned} \tag{A.5}
\] for a constant \(C_0\). In particular a positive continuous periodic density that fails to be smooth cannot occur in (A).

\par\addvspace{4pt}\noindent\emph{Proof.} We prove smoothness by estimating two unit differences. Put \[
 \begin{aligned}
 F_1(t)&=H(t)-t,&
 d_1(y)&=A(y)-A(y+\delta),\\
 F_2(t)&=\log\frac{h(X(t+1))}{B'(X(t+1))},&
 d_2(y)&=\log\frac{h(E_q(y))e^y}{h(y)} .
 \end{aligned}
\] For \(z=X(t)\) and \(y=E_q(z)=X(t+1)\) we have \[
 F_i(t+1)-F_i(t)=d_i(y)\qquad(i=1,2).
\] Indeed \(y+\delta=E_p(z)\) in the first identity, and \(B'(E_q(y))e^y=B'(y)\) in the second.

Fix an integer \(m\ge1\). Take a tail on which the positive definable \(h\) is \(C^m\) by o-minimality. The tail may depend on \(m\). For \(0\le j\le m\), \[
 d_i^{(j)}(y)=O_m(y^{-1-j})\qquad(i=1,2).
\] For \(d_1\) use the mean value theorem over the fixed displacement \(\delta\). The bound \(A^{(j+1)}(y)=O_m(y^{-1-j})\) follows from \(A'(y)\ll1/y\) and (5) by differentiating \(A'=\exp(-L_0)\). For \(d_2\) the case \(j=0\) is (A.3). Inductively, \(y^{1+j}d_2^{(j)}(y)\) has an extended limit by definability. An infinite limit would give a fixed sign and \(|d_2^{(j)}(y)|\ge M y^{-1-j}\) eventually for every fixed \(M>0\). Integrating to infinity would give \(|d_2^{(j-1)}(y)|\ge (M/j)y^{-j}\), contradicting the previous bound.

Consequently all \(z\)-derivatives through order \(m\) of \(d_i(E_q(z))\) are \(O_m(e^{-z})\). A term involving \(d_i^{(j)}\) has a factor \(e^{jz}\). To take time derivatives apply \((1/B'(z))\,d/dz\). Its coefficients under any fixed number of iterations grow at most polynomially in \(z\), since \(1/B'(z)\ll z^2\) and the proof of (5) applies also to \(-\log B'\) with parameter \(q\). Thus the unit differences and their time derivatives through order \(m\) are \(O_m(e^{-X(t)/2})\).

For \(t=n+u\) the latter bounds are summable over late integers \(n\), uniformly on each compact interval of \(u\), since \(X(t+1)\ge X(t)+1\) eventually. Telescoping proves convergence of \(F_i(n+\cdot)\) in \(C^m\) on every such interval. The pointwise limits are \(P\) and \(\log R_*\), respectively, by the drift limit and (A.4), extending to arbitrary compact intervals by integer translation. This argument includes both sides of each integer. As \(m\) was arbitrary, both limits are smooth.

Finally with \(z_j=E_q^{\circ j}(x)\) the increments of \(\log(h(z_j)/B'(z_j))\) are \(d_2(z_j)\). Their absolute sum is \(O(1/x)\) since \(z_{j+1}\ge2z_j\) on a tail. By (A.4) the ratio tends to \(R_*(B(x))\). Exponentiation gives the first estimate in (A.5). Its additive error is \(O(x^{-2})\), which gives the second estimate by integration.~\(\square\)

\section{Fractional compositions and rigidity of interpolation}

Continue under (A). We first locate compositions in the order of germs. Lemma~B.4 and Theorem~B.5 then determine the interpolation up to reparametrization. From this normal form we derive the size of the error at the cut and the exact composition criterion of Theorem~B.8.

As in \cite[Propositions 2.6--2.7]{G9} put \[
 \begin{aligned}
 U_0(w)&=-\log|D(0,w)|,\\ y_k&=U_0(w_k),\\
 S&=U_0\circ s\circ U_0^{-1},\\
 \tau_u(y)&=-\log|D(u,U_0^{-1}(y))|\quad(0\le u<1).
 \end{aligned}
\] Here \(U_0\) is an increasing tail homeomorphism. Extend by \(\tau_{1+u}=\tau_u\circ S\) for \(0\le u<1\) and set \(\tau_2=S\circ S\). Then \(\tau_0=\mathrm{id}\), \(\tau_1=S\) and \(\tau_u(y_k)=V(n+u)\) for \(0\le u\le2\).

\statement{Theorem~B.1 (composition in the order of germs).} Define \[
 \sigma(u)=\int_0^u R_*(v)\,dv,\qquad 0\le u\le2.
\] Then \(\sigma(1+u)=L+\sigma(u)\) for \(0\le u\le1\). For \(0<u,v<1\) the unique cut of \(\tau_u\circ\tau_v\) in the ordered family \((\tau_a)_{0\le a\le2}\) is \[
 c(u,v)=\sigma^{-1}\big(\sigma(u)+\sigma(v)\big).
 \tag{B.1}
\] More precisely, for every fixed \(a<c(u,v)<a'\) in the parameter interval, \[
 \tau_a<\tau_u\circ\tau_v<\tau_{a'}
\] eventually. The cut is symmetric and lies strictly between \(\max(u,v)\) and \(1+\min(u,v)\). For every \(a\ne c(u,v)\) and every fixed integer \(m\ge1\), \[
 \log^{\circ m}(\tau_u(\tau_v(y)))-\log^{\circ m}(\tau_a(y))
 \ \longrightarrow\
 \begin{cases}
 +\infty & a<c(u,v),\\
 -\infty & a>c(u,v).
 \end{cases}
 \tag{B.2}
\] In particular the ratio before taking logarithms tends to infinity or zero, respectively. The formula makes no assertion of equality at the cut.

\par\addvspace{4pt}\noindent\emph{Proof.} Use the primitive \(b\) in the Pfaffian closure from Corollary~A.3. Since \(V(t)=X(t)+O(\log X(t))\) and \(\widehat\beta(y)\ll1/y\), we have \(b(V(t))-b(X(t))=o(1)\). At the samples, for each fixed \(a\in[0,2]\), \[
 b(\tau_a(y_k))-b(y_k)
 =\int_0^a R_k(z)\,dz+o(1)\longrightarrow\sigma(a).
\] The unary limit in the o-minimal closure therefore equals \(\sigma(a)\) on the full tail. Each \(\tau_a\) tends to infinity, so \[
 b(\tau_u(\tau_v(y)))-b(y)\longrightarrow\sigma(u)+\sigma(v).
\] Strict increase of \(b\) and \(\sigma\) proves (B.1) and the inequalities. The strict bounds follow from \(0<\sigma(u),\sigma(v)<L\). Though the proof uses the closure, the cut is definable in \(\mathcal S\) itself as the supremum of the \(a\) satisfying the eventual strict lower inequality. No definability of the primitive in \(\mathcal S\) is needed.

For any \(a<a'\) and fixed \(m\ge1\) we have \[
 \log^{\circ m}\tau_a(y_k)=X(n+a-m)+o(1)
\] by the estimate for \(V\) and \(\log X(t)=X(t-1)+o(1)\). The corresponding difference for \(a'\) minus \(a\) tends to infinity since \(X'=1/B'(X)\to\infty\). By o-minimality the same limit holds on the full tail. Insert a parameter strictly between \(a\) and the cut to obtain (B.2).~\(\square\)

\textbf{Definability of the density.} In fact \(R_*|_{[0,1]}\) is definable in the base. For each fixed \(0<u<1\) the derivative in \(u\) of \(\tau_u(y)\) exists at all large samples and hence on a tail in \(y\). The estimates in Theorem~A.2 give \(V'(t)=X'(t)(1+O(1/X(t)))\) and \(\widehat\beta(V(t))/\widehat\beta(X(t))\to1\). Consequently \[
 \lim_{y\to\infty}\widehat\beta(\tau_u(y))\,\partial_u\tau_u(y)
   = R_*(u)
\] by evaluation at \(y_k\) followed by unary o-minimality. The quantified limit gives the graph on the open interval and the endpoint values are one. The argument for (B.1) only requires a primitive in the closure.

\statement{Corollary~B.2 (coordinate dependence).} In the original parametrization at most one \(v\in(0,1)\) can give a bounded difference between the \(m\)-fold logarithms of \(\tau_v\circ\tau_v\) and \(S\) for even one fixed \(m\ge1\). The only candidate is \(\sigma^{-1}(L/2)\). One can keep the base and samples fixed and choose an admissible analytic time coordinate for which the half-step equality fails with divergence in absolute value in (B.2) at every fixed depth.

\par\addvspace{4pt}\noindent\emph{Proof.} The first assertion follows by taking \(a=1\) in (B.2). Let \(\theta\) be an analytic diffeomorphism with \(\theta'>0\), \(\theta(0)=0\) and \(\theta(t+1)=\theta(t)+1\). Replace \(B\) by \(\theta\circ B\) and \(G(u,w)\) by \(G(\theta^{-1}(u),w)\). The inverse on the unit interval is restricted analytic. The new profile condition holds since \(\theta\) fixes integers. Moreover, \[
 u+\widetilde P(u)=\theta^{-1}(u)+P(\theta^{-1}(u)),\quad
 \widetilde D(u,w)=D(\theta^{-1}(u),w).
\] Thus \(U_0\) and \(S\) are unchanged as germs, and \(\widetilde\tau_u=\tau_{\theta^{-1}(u)}\). Taking \(\theta(t)=t+\epsilon(1-\cos 2\pi t)\) for \(|\epsilon|<1/(2\pi)\) gives distinct inverse images of \(1/2\) as \(\epsilon\) varies. At most one is exceptional.~\(\square\)

\statement{Corollary~B.3 (normalizing the cut).} For an analytic change of coordinate \(\theta\) as in Corollary~B.2, the new cuts equal \(u+v\) for all \(u,v>0\) with \(u+v<1\) if and only if \(\theta=\sigma/L\) on \([0,1]\). Thus there is at most one such change. In the original parametrization additive cuts are equivalent to \(R_*\equiv1\).

\par\addvspace{4pt}\noindent\emph{Proof.} In the changed family the increments of the original primitive \(b\) in the proof of Theorem~B.1 have limits \(\sigma(\theta^{-1}(u))\) on the unit interval. This follows from \(\widetilde\tau_u=\tau_{\theta^{-1}(u)}\). On \([1,2]\) the limits extend by adding \(L\) under translation by one. Thus the indicated condition on the cuts is equivalent to additivity of \(\sigma\circ\theta^{-1}\) on the open triangle. Continuity extends it to the boundary. Subdivision into equal parts and continuity give \(\sigma\circ\theta^{-1}(u)=Lu\) on \([0,1]\). Conversely this identity gives additive cuts. The lift is fixed by unit translation. For \(\theta=\mathrm{id}\) one has \(R_*=\sigma'=L\) in this case, and \(R_*(0)=1\).~\(\square\)

\subsection{Exact coordinates along a successor orbit}

The cut gives strict comparisons away from its boundary. We next determine what the interpolation can do between consecutive samples. For background on ordered groups of definable germs under composition see \cite{Ba}. We use no assumption that such a group is levelled.

Throughout the rest of this appendix put \[
 \alpha(t)=t+P(t),\quad \alpha_0(t)=\alpha(t)-\alpha(0),\quad
 \theta(t)=\sigma(t)/L,\quad
 r(t)=R_*(t)\frac{\alpha'(0)}{\alpha'(t)} .
\] Extend \(\sigma\) to the line by \(\sigma(t+1)=\sigma(t)+L\). By (22), \(\alpha'=1+P'=\omega_0>0\). Thus \(\alpha,\theta\) are smooth increasing diffeomorphisms by Proposition~A.4. They commute with translation by one and their derivatives have positive lower bounds.

Join the profiles along the orbit of the successor \(s\). For each sufficiently large \(w\), integer \(j\ge0\) and \(0\le u<1\), set \[
 \begin{aligned}
 H_w(j+u)&=j+G(u,s^{\circ j}(w)),\\
 \Xi_w(j+u)&=\Xi(u,s^{\circ j}(w)),\\
 V_w(j+u)&=-\log|D(u,s^{\circ j}(w))|.
 \end{aligned}
\] The successor is an increasing homeomorphism between tails with \(s(w)>w\) there by its sample values and o-minimality. A bounded forward orbit would converge to a fixed point by continuity. Thus \(s^{\circ j}(w)\to\infty\) for every sufficiently large \(w\).

\statement{Lemma~B.4 (two exact equations).} For all \(w\) on one tail, \(H_w\) is an increasing homeomorphism from \([0,\infty)\) onto a closed ray and \(H_w(t)-\alpha(t)\to0\) as \(t\to\infty\). There is an increasing homeomorphism \(X_w\) from \([0,\infty)\) onto \([X_w(0),\infty)\) such that \[
 \begin{aligned}
 X_w(t+1)&=E_q(X_w(t)) &&(t\ge0),\\
 X_w(T_w(t))&=X_w(t)+\delta &&(t\ge1),\\
 T_w(t)&=H_w^{-1}(H_w(t-1)+1) &&(t\ge1).
 \end{aligned} \tag{B.3}
\] For every such \(w\) and \(t\ge0\), \(X_{s(w)}(t)=X_w(t+1)\). At each late sample, \(X_{w_k}(t)=X(n_0+k+t)\) for \(t\ge0\). The map \(w\mapsto X_w(0)\) is continuous and tends to infinity. Uniformly for \(t\ge0\) and all large \(w\), \[
 V_w(t)=X_w(t)+O(\log X_w(t)). \tag{B.4}
\]

\par\addvspace{4pt}\noindent\emph{Proof.} We transfer a commutation identity on a fixed interval of times. Inverse iteration then gives the first equation in (B.3). The commutation identity will turn an approximate translation into the second exact equation. The limits defining \(X_w\) and \(\Lambda\) below are external real limits.

\textbf{Step 1. Transfer on finite intervals.} On each fixed bounded interval of nonnegative times the three joined functions form definable families by a finite subdivision. They satisfy \[
 \begin{aligned}
 H_{s(w)}(t)&=H_w(t+1)-1,& H_{w_k}(t)&=H(n+t)-n,\\
 \Xi_{s(w)}(t)&=\Xi_w(t+1),& V_{s(w)}(t)&=V_w(t+1),
 \end{aligned}\qquad n=n_0+k. \tag{B.5}
\] For all large \(w\), \(G(\cdot,w)\) is continuous and strictly increasing with left limit \(1+G(0,s(w))\) at \(1\). Also \(D(\cdot,w)\) has no zero and \(d_*(w)=\sup_{0\le u<1}|D(u,w)|\to0\). The first properties are definable conditions on \(w\) holding at all late samples. The last follows from the unary limit of the definable supremum, finite on a tail and tending to zero along the samples. Thus \(H_w\) is continuous and strictly increasing even at the joins, with \[
 |H_w(j+u)-\alpha(j+u)|\le d_*(s^{\circ j}(w)).
\] This bound tends to zero for fixed \(w\) as \(j\to\infty\). It is also bounded by \(\sup_{\zeta\ge w}d_*(\zeta)\), which tends to zero uniformly in time as \(w\to\infty\). Hence \(H_w\) maps onto a closed ray. Continuity at the joins for \(V_w\) and \(\Xi_w\) follows from \[
 V_w(t)=-\log|H_w(t)-\alpha(t)|,\qquad
 \Xi_w(t)=\log(V_w(t+1)-V_w(t)+q).
\]

The time change \(T_w\) in (B.3) is defined for \(t\ge1\). Write \(\widetilde T_w(t)=T_w(t-1)+1\) for \(t\ge2\). Since \(\alpha(t-1)+1=\alpha(t)\), \[
 |T_w(t)-t|\le \frac{2}{\inf\alpha'}\sup_{\zeta\ge w}d_*(\zeta)\le1/16
\] after a single enlargement of the lower bound on \(w\). The same bound holds for \(\widetilde T_w\) and both inverses on their domains. By (B.5), \(T_{s(w)}(t)=T_w(t+1)-1\) for \(t\ge1\). The same shift rule holds for \(\widetilde T_w\) for \(t\ge2\), and for their inverses for \(t\ge3\). For example the inverse image of such a \(t\) under \(\widetilde T_{s(w)}\) is at least \(t-1/16>2\), so the forward rule applies there.

For a constant \(K\) independent of \(w,t\) we have \[
 \begin{aligned}
 |\Xi_w(t+1)-E_q(\Xi_w(t))|&\le K e^{-\Xi_w(t)} &&(t\ge0),\\
 \Xi_w(t')-\Xi_w(t)&\ge t'-t-K e^{-2\Xi_w(t)}
       &&(0\le t<t'\le t+1),\\
 |\Xi_w(T_w(t))-\Xi_w(t)-\delta|&\le K e^{-2\Xi_w(t)} &&(t\ge1),\\
 |V_w(t)-\Xi_w(t)|&\le K\log\Xi_w(t) &&(t\ge0).
 \end{aligned} \tag{B.6}
\] Also \(\inf_{0\le u<1}\Xi(u,w)\to\infty\) by (A.2) and o-minimality, so all \(\Xi_w(t)\) are uniformly large. To check (B.6), first take \(w=w_k\). Then \(\Xi_w(t)=X(n+t)+O(e^{-2X(n+t)})\) by (A.2). Applying \(E_q\) costs a factor \(O(e^{X(n+t)})\), giving the first estimate. The second uses \(X'\ge1\) eventually. The third follows from \(X(n+T_w(t))=X(n+t)+\delta\) by \S{}5, since the fixed displacement changes the exponential error bound by only a constant factor. The last follows from the estimate for \(V\) in the proof of Proposition~A.1. Fix \(K\) first and quantify over \(0\le t\le1\) in the first, second and fourth inequalities, including all the indicated \(t'\) in the second. In the third use \(1\le t\le2\), solving for \(T_w(t)\) on a bounded interval by the displacement bound. These definable conditions transfer to a tail. Applying (B.5) at forward iterates of \(w\) proves the inequalities over the stated domains.

Put \(\widehat T_w=\widetilde T_w\circ T_w\circ\widetilde T_w^{-1}\). We claim \[
 T_w\circ\widehat T_w=\widehat T_w\circ T_w\qquad(t\ge4). \tag{B.7}
\] At a sample, in the coordinate \(x=X(n+t)\), the maps \(T_w,\widetilde T_w\) act by \(x\mapsto x+\delta\) and \(x\mapsto E_q(L_q(x)+\delta)=e^\delta(x+q)-q\). Thus \(\widehat T_w\) acts by translation by \(\delta e^\delta\). The two translations commute. On \([4,5]\) each side of (B.7) uses four factors, so all intermediate times are in \([4-4/16,5+4/16]\subset[3,6]\). The required inverse graphs use only \(H_w\) on \([0,7]\). Commutation throughout this window is therefore a single definable condition on \(w\). Transfer followed by the shift rules proves (B.7) for \(t\ge4\). This argument involves no definability of the set of samples.

\textbf{Step 2. Inverse iteration.} Write \(a_i=\Xi_w(t+i)\) for \(i\ge0\). The first line of (B.6) gives \(a_{i+1}\ge a_i+1\) and \(a_{i+1}+q=e^{a_i}(1+O(e^{-2a_i}))\). In particular \[
 |L_q(a_{i+1})-a_i|\le 2K e^{-2a_i}.
\] On the intervals \(J_i=[a_i-1,a_i+1]\) we may take \(L_q\) to have Lipschitz constant at most \(1/2\), with the last bound also below \(1/2\). Hence \(L_q(J_{i+1})\subset J_i\). Every inverse iterate below is defined, and successive approximations differ by at most \(2K e^{-2a_0}(e^{-2}/2)^m\). Thus \[
 X_w(t)=\lim_{m\to\infty}L_q^{\circ m}(\Xi_w(t+m)),\qquad
 |X_w(t)-\Xi_w(t)|=O(e^{-2\Xi_w(t)}) \tag{B.8}
\] with convergence uniform in \(t\ge0\) and all large \(w\). The last estimate in (B.6) gives (B.4). Taking \(L_q\) of the limit at \(t+1\) gives the limit at \(t\), and (B.5) gives \(X_{s(w)}(t)=X_w(t+1)\). At \(w=w_k\), the true value \(X(n+t+m)\) belongs to \(J_m\) by (A.2). Applying the same contractions to that value yields \(X(n+t)\), proving the sample identity in the limit.

Uniform convergence gives continuity in \(t\). For fixed \(t<t'\le t+1\), the second inequality of (B.6) and (B.8) imply \(X_w(t'+m)>X_w(t+m)\) for all sufficiently large integers \(m\). Apply the increasing inverse \(L_q^{\circ m}\) to both sides to get \(X_w(t')>X_w(t)\). Subdivision gives strict increase everywhere. The unit equation gives unboundedness. Finally \(X_w(0)\to\infty\) with \(w\), and the approximations at time zero use \(\Xi_0\) and \(s\) on a common \(s\)-invariant tail of continuity. Their uniform limit is continuous in \(w\) there.

\textbf{Step 3. Exact translation.} For background on simultaneous Abel equations see \cite{Zd} and \cite{JLZ}. Here we construct the required function by a limit and use the exponential conjugacy to determine it.

Fix \(w\) and conjugate \(T_w,\widetilde T_w,\widehat T_w\) by \(X_w\), obtaining respectively \[
 f=X_w\circ T_w\circ X_w^{-1},\qquad
 M=E_q\circ f\circ L_q,\qquad f_1=M\circ f\circ M^{-1}.
\] Write \(I_j=[X_w(j),\infty)\). In the coordinate \(X_w^{-1}\) each of \(f,M\) and their inverses moves time by at most \(1/16\). The maps \(f,f^{-1},M,M^{-1}\) are defined at least on \(I_1,I_2,I_2,I_3\), respectively. Thus \(f_1\) is defined on \(I_3\) and moves time by at most \(3/16\). Equation (B.7) gives \(f\circ f_1=f_1\circ f\) on \(I_4\).

The third estimate in (B.6) and (B.8) give \(f(x)=x+\delta+O(e^{-2x})\) uniformly on \(I_1\). Indeed \(\Xi_w(T_w(t))=\Xi_w(t)+O(1)\), so both approximation errors have the required size. Consequently \[
 M(x)=e^{\delta+O((x+q)^{-2})}(x+q)-q
     =e^\delta(x+q)-q+O(1/x),\qquad
 f_1(x)-x\longrightarrow\delta e^\delta. \tag{B.9}
\] For the limit subtract \(M(z)\) from \(M(f(z))\) with \(z=M^{-1}(x)\).

Let \(\varepsilon=\operatorname{sgn}\delta\) and \(f^\varepsilon\) denote \(f\) or its inverse. On \(I_2\) we have \(f^\varepsilon(x)=x+|\delta|+O(e^{-2x})\). For the inverse use \(f^{-1}(I_2)\subset I_1\) and \(f^{-1}(x)=x+O(1)\) before substituting in the error term. Increase the lower bound on \(w\) so that \(f^\varepsilon\) advances by at least \(|\delta|/2\) on \(I_2\). Its \(i\)th iterate is at least \(x+i|\delta|/2\). Thus \[
 \Lambda(x)=\lim_{i\to\infty}\big((f^\varepsilon)^{\circ i}(x)-i|\delta|\big)
           =x+O(e^{-2x})\quad(x\in I_2),
\] since successive differences are \(O(e^{-2x-i|\delta|})\). Shifting the index gives \(\Lambda\circ f^\varepsilon=\Lambda+|\delta|\) on \(I_2\), hence \(\Lambda\circ f=\Lambda+\delta\) on \(I_3\) for either sign. For the negative sign apply the first identity at \(f(x)\in I_2\).

We use the following observation three times. If \(\Delta_*(f(x))=\Delta_*(x)\) on \(I_j\) for \(j\ge3\), with both sides defined, and \(\Delta_*\) has a finite limit at infinity, it is equal to that limit on \(I_j\). For \(\delta>0\) iterate \(f\). For \(\delta<0\) apply the identity at \(f^{-1}(x)\) and its successive inverse images, which remain in \(I_j\) and tend to infinity.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  On \(I_4\), both \(f(x)\) and \(f_1(x)\) lie in \(I_3\). Commutation gives \[
  \Lambda(f_1(f(x)))-\Lambda(f(x))
     =\Lambda(f(f_1(x)))-\Lambda(f(x))
     =\Lambda(f_1(x))-\Lambda(x).
  \] The limit in (B.9) therefore gives \(\Lambda\circ f_1=\Lambda+\delta e^\delta\) on \(I_4\).
\item
  On \(I_5\), \(M(x)\in I_4\). Since \(M\circ f=f_1\circ M\), the increment of \(\Lambda\circ M\) under \(f\) is \(\delta e^\delta\), exactly that of \(e^\delta\Lambda\). Their difference tends to \((e^\delta-1)q\) by (B.9). Hence \[
  \Lambda(M(x))+q=e^\delta(\Lambda(x)+q)\qquad(x\in I_5).
  \]
\item
  Put \(\varrho(x)=(\Lambda(E_q(x))+q)e^{-\Lambda(x)}\). It tends to one. For \(x\in I_5\), \(E_q(x)\in I_6\), so the last identity and \(E_q\circ f=M\circ E_q\) give \[
  \varrho(f(x))=e^\delta(\Lambda(E_q(x))+q)e^{-\Lambda(x)-\delta}
                 =\varrho(x).
  \] Thus \(\varrho=1\) on \(I_5\), or \(\Lambda\circ E_q=E_q\circ\Lambda\).
\end{enumerate}

For \(x\in I_5\), \(E_q^{\circ i}(\Lambda(x))-E_q^{\circ i}(x)=\Lambda(E_q^{\circ i}(x))-E_q^{\circ i}(x)\to0\). Both starting points are in a forward invariant ray on which \(E_q'\ge2\), by the uniform bound for \(\Lambda(x)-x\). Expansion forces \(\Lambda(x)=x\). As \(f(I_6)\subset I_5\), we get \(f(x)=x+\delta\) on \(I_6\). No inverse of \(\Lambda\) has been used.

The starting time \(6\) is independent of \(w\). For \(w'=s^{\circ5}(w)\) and \(t\ge1\) the shift rules give \[
 X_{w'}(T_{w'}(t))=X_w(T_w(t+5))=X_w(t+5)+\delta=X_{w'}(t)+\delta.
\] As \(s^{\circ5}\) maps onto a tail, this proves (B.3) on the claimed common domain.~\(\square\)

\subsection{Normal form of the interpolation}

Put \[
 \chi=\theta\circ\alpha^{-1},\qquad
 \kappa=\chi^{-1}=\alpha\circ\theta^{-1}.
\] These smooth lifts have positive derivatives and commute with translation by one. We use the normalized coordinates \[
 A_\theta=\chi\circ A,\qquad B_\theta=\theta\circ B,\qquad
 N=A_\theta-B_\theta.
\] The functions \(A_\theta,B_\theta\) are Abel coordinates for \(E_p,E_q\), respectively, and their difference \(N\) tends to zero. Indeed \(\chi(\alpha(B(x)))=B_\theta(x)\) and \(A(x)-\alpha(B(x))\to0\), while \(\chi'\) is bounded. The sign of \(N\) is eventually the sign of \(\delta=q-p\) by the estimate for \(F\) in Theorem~A.2. For \(0\le a\le2\) write \[
 \Phi_a(x)=B_\theta^{-1}(B_\theta(x)+\theta(a)),\qquad
 \mathcal J_a(x)=-\log|\kappa(\theta(a)+N(x))-\kappa(\theta(a))|.
\]

\statement{Theorem~B.5 (normal form).} Assume (A). There is an increasing homeomorphism \(\ell_G\) between tails with \(\ell_G(w_k)=n_0+k\) for all large \(k\) and \(\ell_G(s(w))=\ell_G(w)+1\) such that \[
 \begin{aligned}
 z&=B_\theta^{-1}(\theta(u)+\ell_G(w)),\\
 G(u,w)&=\kappa(A_\theta(z)-\ell_G(w))
        =\kappa(\theta(u)+N(z))
 \end{aligned} \tag{B.10}
\] for all sufficiently large \(w\) and all \(0\le u<1\). The scale \(\ell_G\) is unique as a germ. The function \(\mathcal J_0\) is an increasing homeomorphism between tails, and on one common tail \[
 \tau_a=\mathcal J_a\circ\Phi_a\circ\mathcal J_0^{-1}
 \qquad(0\le a\le2). \tag{B.11}
\] Thus \(A,B,R_*\) determine the entire family there. The scale and the factors in (B.11) are not assumed definable.

\par\addvspace{4pt}\noindent\emph{Proof.} Take \(X_w\) from Lemma~B.4. Fix \(w\) in its common domain and \(a\in[0,1]\). Take \(y=V_w(j)=U_0(s^{\circ j}(w))\) with \(j\to\infty\) through the integers. Then \(\tau_a(y)=V_w(j+a)\), also at \(a=1\). The full-tail limit in the proof of Theorem~B.1 gives \[
 b(X_w(j+a))-b(X_w(j))\longrightarrow\sigma(a).
\] Indeed (B.4) and \(b'(x)\ll1/x\) allow us to replace each \(V_w(t)\) by \(X_w(t)\) with an error of \(O(\log X_w(t)/X_w(t))\) in the value of \(b\). By (A.5), \[
 b(x)=L B_\theta(x)+C_0+O(1/x). \tag{B.12}
\] The difference \(B_\theta(X_w(j+a))-B_\theta(X_w(j))\) is independent of \(j\) by the Abel identity for \(E_q\). Its value is therefore \(\sigma(a)/L=\theta(a)\). Extending by whole units gives \[
 B_\theta(X_w(t))=\theta(t)+\ell_G(w)\quad(t\ge0),\qquad
 \ell_G(w)=B_\theta(X_w(0)). \tag{B.13}
\] This comparison used a separate limit for each fixed \(w,a\). The resulting identity holds for every such pair on the original common domain. In particular \(\ell_G(w_k)=n_0+k\) and \(\ell_G(s(w))=\ell_G(w)+1\).

We now compare two Abel coordinates. Set \(A_w=H_w\circ X_w^{-1}\). If \(x=X_w(t-1)\) for \(t\ge1\), then \[
 E_p(x)=E_q(x)+\delta=X_w(T_w(t))
\] by (B.3). Thus \(A_w(E_p(x))=H_w(t-1)+1=A_w(x)+1\) for \(x\ge X_w(0)\). On this same ray the function \(x\mapsto\kappa(A_\theta(x)-\ell_G(w))\) also satisfies the Abel equation for \(E_p\). At \(x=X_w(t)\) its value is \[
 \kappa\big(\theta(t)+N(X_w(t))\big)=\alpha(t)+o(1)
 \qquad(t\to\infty)
\] by (B.13) and boundedness of \(\kappa'\). This agrees with \(H_w(t)\) up to \(o(1)\). The difference of the two solutions is invariant under \(E_p\) and tends to zero, hence vanishes on the ray by iteration. Taking \(t=u\) gives (B.10).

Write \(Z(w)=X_w(0)\). We have \(U_0(w)=\mathcal J_0(Z(w))\). Since \(U_0\) is injective and \(Z\) is continuous with limit infinity, \(Z\) is an increasing homeomorphism between tails. So are \(\ell_G=B_\theta\circ Z\) and \(\mathcal J_0=U_0\circ Z^{-1}\). This also proves uniqueness of \(\ell_G\) in (B.10) by setting \(u=0\). For \(0\le a\le2\), \(X_w(a)=\Phi_a(Z(w))\) and \(V_w(a)=\mathcal J_a(X_w(a))\) by the formula for \(A_w\). Here \(H_w(a)-\alpha(a)=D(a-j,s^{\circ j}(w))\) for \(j=\lfloor a\rfloor\). Since \(V_w(a)=\tau_a(U_0(w))\), we obtain (B.11) simultaneously for all phases.~\(\square\)

The normal form gives uniqueness up to reparametrization for each density that occurs. Proposition~A.4 excludes nonsmooth densities. We do not assert that every positive smooth periodic density with value one at zero occurs.

\textbf{The scale in the Pfaffian closure.} Under (A) alone, \(\ell_G'\) exists and is definable on a tail in \(\mathcal S_G=(\mathbb R_{\mathrm{an}},G)\). Consequently the Pfaffian closure of this reduct defines \(\ell_G\) there. To see this, put \(G_0(w)=G(0,w)\) and \(D_\theta=N\circ B_\theta^{-1}\). By (B.10), \[
 \chi(G(u,w))-\theta(u)=D_\theta(\theta(u)+\ell_G(w)).
\] The function \(D_\theta\) is \(C^1\) and strictly monotone on a tail. Indeed \(D_\theta\circ\ell_G=\chi\circ G_0\), and \(G_0=\alpha(0)+\operatorname{sgn}(\delta)\exp(-U_0)\) on a tail. Differentiate the two-variable identity above at \(u=0\) from the right, holding \(w\) fixed. This gives \[
 D_\theta'(\ell_G(w))=
 \frac{\chi'(G_0(w))\,\partial_u^+G(0,w)}{\theta'(0)}-1 .
\] The right side is definable in the reduct. In fact (A) holds in the reduct, and the density calculation after Theorem~B.1 gives definability of \(R_*\) on the unit interval there. Near \(\alpha(0)\) we have \(\chi'(t)=R_*(\alpha^{-1}(t))/(L\alpha'(\alpha^{-1}(t)))\) by periodic extension of \(R_*\). The real constant \(L\) is allowed, and only the derivative of \(\chi\) is needed here. The displayed derivative cannot vanish on a tail, since \(\ell_G\) maps onto a tail and \(D_\theta\) is strictly monotone. Thus it is eventually nonzero by o-minimality. On a \(C^1\) tail of \(G_0\), local inversion now gives \[
 \ell_G'(w)=\frac{\chi'(G_0(w))G_0'(w)}{D_\theta'(\ell_G(w))}.
\] This proves the derivative assertion. Taking a primitive on a \(C^1\) tail as in Corollary~A.3 and adjusting the additive constant gives the claim about the closure.

If \(\Omega\) is sparse, \(\ell_G\) cannot already be definable in the base \(\mathcal S\). Otherwise the quotients \(\ell_G(w_j)/\ell_G(w_k)\) at late samples would give a dense subset of the positive reals, contrary to sparsity after extending the quotient map by zero off its domain.

\subsection{The difference at the cut}

Write \(h=\widehat\beta\) and \(\beta=B_\theta'\). By (A.5), \[
 h(x)=L\beta(x)(1+O(1/x)),\qquad
 x^{-2}\ll\beta(x)\ll x^{-1},\qquad
 (\log\beta)'(x)=O(1/x).
\] The last two estimates follow from \(\beta=\theta'(B)B'\), the bounds in Proposition~A.1 and smoothness of the lift \(\theta\) with \(\min\theta'>0\).

\statement{Proposition~B.6 (unit shift and leading error).} Under (A), for every \(0\le v\le2\), \[
 \frac{S(\tau_v(y))}{\tau_v(S(y))}\longrightarrow r(v). \tag{B.14}
\] For fixed \(0<u,v<1\) let \(c=c(u,v)\) and \(D_{u,v}=\tau_u\circ\tau_v-\tau_c\). Then \[
 \begin{aligned}
 \frac{\tau_u(\tau_v(y))}{\tau_c(y)}&\longrightarrow1,\qquad
 \frac{h(\tau_v(y))}{h(\tau_c(y))}\longrightarrow\infty,\\
 D_{u,v}(y)&=(\log r(v)+o(1))\frac{h(\tau_v(y))}{h(\tau_c(y))}.
 \end{aligned} \tag{B.15}
\] In particular a ratio tending to one at the cut allows an unbounded difference.

\par\addvspace{4pt}\noindent\emph{Proof.} First compare the output coordinates \(\mathcal J_a\). Put \(F=A-\alpha\circ B\) as in Theorem~A.2. Its proof gives \(F'/F\to-1\) and \(-\log|F(x)|=x+O(\log x)\). Writing \(C_*=\alpha\circ B\), we have \[
 N=\chi'(A)F+O(F^2),\qquad
 N'=\chi'(A)F'+(\chi'(A)-\chi'(C_*))C_*'.
\] Since \(C_*'=O(1/x)\) and \(\chi'\) is bounded above and away from zero with bounded derivative, \(N'/N\to-1\) and \(-\log|N(x)|=x+O(\log x)\). Taylor expansion and direct differentiation of \(\mathcal J_a\) now give, uniformly in \(0\le a\le2\), \[
 \begin{aligned}
 \mathcal J_a(x)&=-\log|N(x)|-\log\kappa'(\theta(a))+O(|N(x)|),\\
 \mathcal J_a'(x)&=-\frac{\kappa'(\theta(a)+N(x))\,N'(x)}
 {\kappa(\theta(a)+N(x))-\kappa(\theta(a))}\longrightarrow1 .
 \end{aligned}
\] Here \(\kappa'(\theta(a))=L\alpha'(a)/R_*(a)\), so \(\kappa'(0)/\kappa'(\theta(a))=r(a)\). Set \(W_a=\mathcal J_0^{-1}\circ\mathcal J_a\). Subtraction and the mean value theorem give \[
 \begin{aligned}
 \mathcal J_a(x)-\mathcal J_0(x)&=\log r(a)+O(|N(x)|),\\
 W_a(x)-x&=(1+o(1))\big(\log r(a)+O(|N(x)|)\big).
 \end{aligned} \tag{B.16}
\] Indeed both arguments of \(\mathcal J_0\) in the mean value estimate tend to infinity uniformly, by \(\mathcal J_a(x)=x+O(\log x)\).

Put \(x=\mathcal J_0^{-1}(y)\) and \(z=\Phi_v(x)\). Since \(\Phi_1=E_q\), \(\mathcal J_1=\mathcal J_0\) and \(\Phi_v\) commutes with \(E_q\), (B.11) gives \[
 S(\tau_v(y))=\mathcal J_0(E_q(W_v(z))),\qquad
 \tau_v(S(y))=\mathcal J_v(E_q(z)).
\] Their ratio is asymptotic to \(\exp(W_v(z)-z)\), proving (B.14).

For the interior pair put \(z_c=\Phi_c(x)=\Phi_u(z)\), \(\epsilon=W_v(z)-z\) and \(p_*=\Phi_u(z+\epsilon)\). By (B.16) we have \(\epsilon=O(1)\). We first prove \[
 \frac{p_*}{z_c}\to1,\qquad
 p_*-z_c=(1+o(1))\epsilon\,\frac{\beta(z)}{\beta(z_c)}. \tag{B.17}
\] For this purpose write \(Q_*=B_\theta^{-1}\) and \(t_*=B_\theta(z)\). We have \(z=Q_*(t_*)\), \(z_c=Q_*(t_*+\theta(u))\) and \(L_q(z_c)=Q_*(t_*+\theta(u)-1)\). As in \S{}6.1, \[
 (\log Q_*)'(t)=\frac1{Q_*(t)\beta(Q_*(t))}\to\infty,\qquad
 \log Q_*(t)=Q_*(t-1)+o(1).
\] Indeed \(x B'(x)=x B'(L_q(x))/(x+q)\to0\). For any fixed \(\Delta t>0\), integrating the first limit gives \(Q_*(t+\Delta t)/Q_*(t)\to\infty\). Applying this at \(t-1\) and using the second identity gives \(\log Q_*(t+\Delta t)/\log Q_*(t)\to\infty\). Thus for each fixed \(k>0\), \[
 z^k=o(z_c),\qquad L_q(z_c)^k=o(z)
\] because \(0<\theta(u)<1\). In particular \(\beta(z)/\beta(z_c)\to\infty\). Also \[
 (z_c+q)\beta(z_c)=\beta(L_q(z_c))\gg L_q(z_c)^{-2},
 \qquad \beta(z)=o(z_c\beta(z_c)).
\]

By construction, \[
 B_\theta(p_*)-B_\theta(z_c)=B_\theta(z+\epsilon)-B_\theta(z)
                           =(1+o(1))\epsilon\beta(z).
\] This is \(o(z_c\beta(z_c))\). On \([z_c/2,2z_c]\) the logarithmic derivative bound makes \(\beta\) comparable to \(\beta(z_c)\). Reaching either endpoint would therefore require an increment of magnitude at least a fixed multiple of \(z_c\beta(z_c)\). Thus \(p_*\) lies inside this interval and \(|p_*-z_c|=o(z_c)\). On the shorter segment between \(p_*\) and \(z_c\) the ratio \(\beta/\beta(z_c)\) tends uniformly to one. This proves (B.17), including the case \(\epsilon=0\) by the integral formula for increments.

Now \(\tau_u(\tau_v(y))=\mathcal J_u(p_*)\) and \(\tau_c(y)=\mathcal J_c(z_c)\). The first limit of (B.15) follows. Subtracting via \(\mathcal J_u(z_c)\) and using \(\mathcal J_u'\to1\) and (B.16) gives the finer estimate \[
 D_{u,v}(y)=(1+o(1))\epsilon\,\frac{\beta(z)}{\beta(z_c)}
             +\log\frac{r(u)}{r(c)}+o(1). \tag{B.18}
\] Since \(\tau_v(y)\sim z\), \(\tau_c(y)\sim z_c\) and \(h\sim L\beta\), the logarithmic derivative bound permits replacing the quotient of derivatives by the asymptotically equal quotient in (B.15). Equations (B.16) and (B.18) finish the proof.~\(\square\)

\statement{Corollary~B.7 (finite differences).} For fixed \(0<u,v<1\) the difference \(D_{u,v}\) is bounded on a tail if and only if \(r(v)=1\). In that case \[
 D_{u,v}(y)\longrightarrow\log\frac{r(u)}{r(c(u,v))}. \tag{B.19}
\] A single exact composition therefore requires both \(r(v)=1\) and \(r(u)=r(c(u,v))\).

\par\addvspace{4pt}\noindent\emph{Proof.} For \(r(v)\ne1\), (B.15) gives divergence with the sign of \(\log r(v)\). For \(r(v)=1\), (B.16) gives \(\epsilon=O(|N(z)|)\). In the preceding notation \(\log z_c=L_q(z_c)+o(1)=o(z)\), whereas \(|N(z)|=\exp(-z+O(\log z))\). Thus \(|N(z)|\beta(z)/\beta(z_c)\ll |N(z)|z_c^2\to0\). Now (B.18) proves (B.19).~\(\square\)

\subsection{Exact composition and the unit test}

\statement{Theorem~B.8 (exact composition).} Assume (A). Extend \(c\) to \([0,1]^2\) by (B.1) and put \(D_{u,v}=\tau_u\circ\tau_v-\tau_{c(u,v)}\). The following conditions are equivalent.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(r\equiv1\), equivalently \(\theta=\alpha_0\).
\item
  For every fixed \(0<u,v<1\), \(D_{u,v}\) is bounded on a tail that may depend on the pair.
\item
  For each integer \(m\ge1\) there is a \(y_m^*\) such that \[
  \sup_{(u,v)\in[0,1]^2}|D_{u,v}(y)|<1/\exp^{\circ m}(y)
  \qquad(y\ge y_m^*).
  \]
\item
  There is a single \(y^*\) such that \(D_{u,v}(y)=0\) for all \(y\ge y^*\) and all \((u,v)\in[0,1]^2\).
\item
  \(D_{u,v}=0\) as a germ for every \(0<u,v<1\) with \(c(u,v)<1\).
\end{enumerate}

We impose no growth bound on the structure and do not require it to define an Abel coordinate. Under these equivalent conditions \(R_*=\alpha'/\alpha'(0)\) and \(L=1/\alpha'(0)\). The normalized lift \(\theta=\alpha_0\) is nowhere real analytic. One increasing homeomorphism \(\Psi\) between tails simultaneously conjugates the shifts to translations by \(\alpha_0(a)\) for \(0\le a\le2\).

Independently of conditions 1--5, no admissible analytic choice of clock yields \(\tau_u\circ\tau_v=\tau_{u+v}\) as germs for all positive \(u,v\) with \(u+v<1\).

\par\addvspace{4pt}\noindent\emph{Proof.} Condition 2 implies 1 by Corollary~B.7, since each \(0<v<1\) occurs as the inner phase and \(r(0)=1\). Under condition 5 choose, for each such \(v\), a positive \(u\) small enough that \(\theta(u)+\theta(v)<1\). The same corollary gives \(r(v)=1\) again.

For the equivalence within condition 1, integrate \(R_*=\alpha'/\alpha'(0)\) and use \(\int_0^1\alpha'=1\). Conversely differentiate \(\theta=\alpha_0\) and use \(R_*(0)=1\). The lift \(\alpha_0\) is nowhere real analytic by \cite[Theorem~6.6]{T} as applied in \cite[\S{}1]{G8}, since \(p\ne q\). When \(\theta=\alpha_0\) we have \(\chi(t)=t-\alpha(0)\) and \(\kappa(t)=t+\alpha(0)\). Thus all \(\mathcal J_a\) in Theorem~B.5 are the same function \(-\log|N|\), where now \(N=A-\alpha(0)-\alpha_0\circ B\). Conjugating (B.11) gives \[
 \Psi(\tau_a(y))=\Psi(y)+\alpha_0(a),\qquad
 \Psi=B_\theta\circ\mathcal J_0^{-1}\qquad(0\le a\le2). \tag{B.20}
\] The common tail is forward invariant under these shifts because \(\Psi\) is increasing. The identity \(\alpha_0(c(u,v))=\alpha_0(u)+\alpha_0(v)\) and injectivity of \(\Psi\) give condition 4. Finally 4 implies both 5 and 3, and 3 implies 2.

For the final assertion, assume only the standing hypotheses of the appendix, including (A). Suppose \(\tau_u\circ\tau_v=\tau_{u+v}\) as germs for every \(u,v>0\) with \(u+v<1\). The uniqueness of the cut in Theorem~B.1 forces \(c(u,v)=u+v\) throughout this triangle. Hence \(R_*\equiv1\) by Corollary~B.3. Thus \(\theta=\mathrm{id}\), so \(c(u,v)<1\) is equivalent to \(u+v<1\) for interior pairs. The assumed law now gives condition 5. Then condition 1 gives \(\alpha_0=\mathrm{id}\), making \(P\) constant. This contradicts \cite[Theorem~6.6]{T} for any admissible analytic pair with \(p\ne q\).~\(\square\)

\statement{Proposition~B.9 (a test at one unit).} Under (A) the following are equivalent.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(\tau_u\circ\tau_v=\tau_{c(u,v)}\) as germs for all \(0<u,v<1\).
\item
  This equality holds for all ordered pairs with \(c(u,v)=1\).
\item
  \(S\circ\tau_v=\tau_v\circ S\) as germs for every \(0<v<1\).
\end{enumerate}

Moreover, for a single \(0<v<1\), commutation with \(S\) is equivalent to the following identity for all sufficiently small \(t\) with \(\delta t>0\). \[
 \kappa(\theta(v)+t)-\kappa(\theta(v))=\kappa(t)-\kappa(0). \tag{B.21}
\]

\par\addvspace{4pt}\noindent\emph{Proof.} The first condition implies the second. Given \(v\), take \(u=\theta^{-1}(1-\theta(v))\). The second condition gives \(\tau_u\circ\tau_v=S=\tau_v\circ\tau_u\), so \(\tau_v\) commutes with \(S\). Under the third condition (B.14) gives \(r\equiv1\), so Theorem~B.8 gives even a common tail of equality.

For the individual assertion, recall \(W_v=\mathcal J_0^{-1}\circ\mathcal J_v\) and \(W_v(x)\sim x\) from (B.16). Since \(\Phi_1=E_q\) and \(\mathcal J_1=\mathcal J_0\), (B.11) shows that conjugation by \(\mathcal J_0^{-1}\) sends \(S\) to \(E_q\) and \(\tau_v\) to \(W_v\circ\Phi_v\). As \(\Phi_v\) is a tail homeomorphism commuting with \(E_q\), the required commutation is equivalent to \(W_v\circ E_q=E_q\circ W_v\). But \(W_v(x)\sim x\), so this last equality gives \[
 W_v(x)-x=\log\frac{W_v(E_q(x))+q}{E_q(x)+q}\longrightarrow0 .
\] Expansion under \(E_q\) forces \(W_v(x)=x\) on a tail. Conversely the identity map commutes with \(E_q\). Thus the condition is precisely \(\mathcal J_v=\mathcal J_0\) as germs. The two increments of \(\kappa\) have the same sign, and the continuous function \(N\) tends to zero with the sign of \(\delta\), taking every sufficiently small value on that side. This proves (B.21).~\(\square\)

For one pair \(0<u,v<1\), suppose \(\tau_u\) and \(\tau_v\) commute with \(S\). Then \(\tau_u\circ\tau_v=\tau_{c(u,v)}\) as germs \textbf{if and only if} \(\tau_{c(u,v)}\) also commutes with \(S\). Necessity follows by composing the two commutation identities. For sufficiency, (B.21) makes each corresponding \(\mathcal J_a\) equal to \(\mathcal J_0\) on a tail. For \(1\le a<2\) cancel \(S\) on the right in the commutation identity for \(\tau_a=\tau_{a-1}\circ S\) and use \(\mathcal J_a=\mathcal J_{a-1}\). At integer phases \(\mathcal J_a=\mathcal J_0\) directly. Apply (B.11) and \(\Phi_u\circ\Phi_v=\Phi_{c(u,v)}\).

\subsection{Recovery from one Abel coordinate}

\statement{Theorem~B.10 (recovery from one Abel coordinate).} Assume (A). Let \(\mathcal T\) be an o-minimal expansion of \(\mathcal S_G\). Suppose \(\mathcal T\) defines on a tail a real function \(C\) satisfying \[
 C(E_i(x))=C(x)+1\qquad\text{for some }i\in\{p,q\}. \tag{B.22}
\] Then \(\mathcal T\) defines both \(A_\theta\) and \(B_\theta\) on tails, the scale \(\ell_G\) in (B.10), and the restrictions of \(\theta,\chi,\kappa\) to each fixed compact interval. There is no further restriction on the density beyond (A) and the compatibility hypothesis (B.22). When \(r\equiv1\) the recovered coordinates are \(A-\alpha(0)\) and \(\alpha_0\circ B\), and \(\Psi\) in (B.20) is also definable in \(\mathcal T\). No regularity of \(C\) is required.

\par\addvspace{4pt}\noindent\emph{Proof.} In the o-minimal Pfaffian closure of \(\mathcal T\), the primitive \(b\) of \(\widehat\beta\) satisfies \[
 b/L=B_\theta+C_0/L+o(1)=A_\theta+C_0/L+o(1)
\] by (B.12). The definable function \(C-b/L\) has an extended limit. Thus so does \(C-A_\theta\) if \(i=p\), or \(C-B_\theta\) if \(i=q\). The relevant difference is invariant under \(E_i\), so forward iteration from any sufficiently late point makes it equal to that limit. The limit is finite and the difference is constant. This recovers the corresponding normalized coordinate in \(\mathcal T\) itself, with a real constant allowed.

For \(0\le a\le1\) and a fixed sufficiently large integer \(m\), use the appropriate one of the identities \[
 \theta(a)=A_\theta(A^{-1}(m+\alpha(a)))-m
          =B_\theta(X(m+a))-m.
\] Both original inverse coordinates on these fixed compact intervals are restricted analytic, and \(\alpha\) on compact intervals is definable by the drift limit and unit translation. Hence \(\theta\), and then \(\chi,\kappa\), are definable on each fixed compact interval. In what follows a fixed compact interval suffices for the values of \(G\) because \(\sup_u|D(u,w)|\to0\).

\textbf{Sampling the other orbit.} Write \(\{i,i'\}=\{p,q\}\) with \(i'\ne i\). We construct an increasing unbounded sequence \((z_k)\) and \(\mathcal T\)-definable functions \(\lambda,M_0\) such that \[
 z_{k+1}=E_{i'}(z_k),\qquad
 \lambda(w_k)=N(z_k),\qquad M_0=N\circ E_{i'}-N. \tag{B.23}
\] We use \(n=n_0+k\) and the identity \[
 \chi(G(u,w_k))-\theta(u)=N(X(n+u))
\] from (A.1) and unit translation.

\begin{itemize}
\tightlist
\item
  For \(i=p\), put \(z_k=X(n)\), \(\lambda(w)=\chi(G(0,w))\) and \(M_0=A_\theta\circ E_q-A_\theta\circ E_p\). The Abel identity for \(B_\theta\) gives (B.23).
\item
  For \(i=q\), fix \(h_*=\alpha(0)+1/2\) and put \(z_k=A^{-1}(n+h_*)\). At late samples \(u\mapsto G(u,w_k)\) increases continuously from \(H(n)-n\) to the left limit \(H(n+1)-n\), whose respective limits are \(\alpha(0)\) and \(\alpha(0)+1\). Thus \(G(u,w_k)=h_*\) has a unique solution in \([0,1)\). Existence and uniqueness are definable conditions, so we obtain a definable solution \(u(w)\) on a tail. Then \(X(n+u(w_k))=z_k\). Put \(\lambda(w)=\chi(h_*)-\theta(u(w))\) and \(M_0=B_\theta\circ E_q-B_\theta\circ E_p\). Now (B.23) follows from the Abel identity for \(A_\theta\).
\end{itemize}

\textbf{Recovery.} Since \(N\to0\), we have \(M_0\to0\). Both formulas for \(M_0\) show that it is nonzero on a tail by \(p\ne q\) and strict increase of the known coordinate. Thus \(M_0\) is eventually strictly monotone by o-minimality. Taking that inverse branch, put \[
 \zeta(w)=M_0^{-1}\big(\lambda(s(w))-\lambda(w)\big).
\] Equation (B.23) gives \(\zeta(w_k)=z_k\) at all late samples. Hence the domain of \(\zeta\) contains a tail, and \(\zeta\) is an increasing homeomorphism between tails after restriction. The definable function \(\widehat N=\lambda\circ\zeta^{-1}\) tends to zero by its sample values and o-minimality. The equation \[
 \widehat N(E_{i'}(x))-\widehat N(x)=M_0(x)
\] holds at all late \(z_k\) and both sides are definable. It therefore holds on a tail. Subtract (B.23) to see that \(\widehat N-N\) is invariant under \(E_{i'}\). It tends to zero, hence vanishes on a tail. Both \(A_\theta\) and \(B_\theta\) are now definable. Finally \(\mathcal J_0\) uses \(\kappa\) only near zero, so \(\ell_G=B_\theta\circ\mathcal J_0^{-1}\circ U_0\) is definable by (B.10). This also proves the assertion about (B.20).~\(\square\)

\textbf{Relation to analytic Abel coordinates.} Chernikov, Kaplan and Padgett \cite[Theorem~1.1]{CKP} prove o-minimality after adjoining to \(\mathbb R_{\mathrm{an}}\) the restriction to \([1,\infty)\) of a real analytic Abel coordinate with positive derivative on \((0,\infty)\) for \(E_i\). Their result applies here only to a parameter \(i\le1\). Compatibility with \(G\) is a further requirement in Theorem~B.10. Compare the limit argument of \cite[\S{}8]{CKP}. Under their hypotheses, \cite[Corollary~8.4]{CKP} rules out a common o-minimal expansion defining two such analytic coordinates on tails for distinct parameters.

In our setting \(A_\theta\) and \(B_\theta\) cannot both be real analytic on tails. Otherwise the identities \(\theta=B_\theta\circ X\) and \(\chi=A_\theta\circ A^{-1}\) on tails would give analytic lifts by unit translation. Then \(\alpha=\chi^{-1}\circ\theta\) would be analytic, contrary to \cite[Theorem~6.6]{T} for \(p\ne q\). In particular, if \(r\equiv1\), the second coordinate \(\alpha_0\circ B\) is nowhere real analytic since \(B\) has a local analytic inverse and \(\alpha_0\) is nowhere real analytic by that theorem.

\textbf{Compatible expansions.} Suppose an o-minimal expansion of \(\mathcal S_G\) defines \((t,x)\mapsto C^{-1}(C(x)+t)\) jointly for \(t\) in a neighborhood of zero and \(x\) on a tail, where \(C\) is a smooth Abel coordinate with positive derivative for either map. Its partial derivative in \(t\) at zero is \(1/C'(x)\). Integrating the reciprocal of this derivative gives a solution of (B.22) in the Pfaffian closure.

\subsection{Realizations and the role of the quantifiers}

\statement{Proposition~B.11 (two families of realizations).} Fix the analytic pair \(A,B\). Let \(\theta\) be a smooth diffeomorphism of the line with \(\theta'>0\), \(\theta(0)=0\) and \(\theta(t+1)=\theta(t)+1\). Write \(\chi=\theta\circ\alpha^{-1}\). If either \(\theta\) or \(\chi\) is real analytic, there is a realization of (A) with \[
 R_*=\theta'/\theta'(0),\qquad \sigma/L=\theta
\] in an exponentially bounded o-minimal expansion of \(\mathbb R_{\mathrm{an}}\).

\par\addvspace{4pt}\noindent\emph{Proof.} Use \(A_\theta=\chi\circ A\), \(B_\theta=\theta\circ B\) and \(\kappa=\chi^{-1}\) for the \textbf{prescribed} lift. Let \(g\) be the increasing conjugacy of \cite[\S{}2, (1a)--(1c)]{G11}, with \(g\circ E_q=E_p\circ g\) and \(g(x)-x\to0\). By \cite[Proposition~5.1]{G11}, \[
 \alpha(B(x))=A(g(x)),\qquad B_\theta(x)=A_\theta(g(x)) \tag{B.24}
\] on a tail. Choose \(C=B_\theta\) if \(\theta\) is analytic and \(C=A_\theta\) if \(\chi\) is analytic. In the first case use \cite[Theorem~3.1]{G11} for the admissible pair \(A,C\) and in the second case for \(B,C\) with the parameters interchanged. Indeed each chosen \(C\) is analytic on a neighborhood of the same closed ray and has positive derivative in its interior. The reversed near-identity conjugacy is \(g^{-1}\) on a tail. Any two such conjugacies agree there since their difference tends to zero along each forward orbit, whereas a nonzero difference would expand by a factor of at least two at each step.

In both cases the resulting exponentially bounded o-minimal structure defines \(g,g^{-1}\) on tails and the shifts \[
 \Phi_C(w,t)=C^{-1}(C(w)+t)\qquad(0\le t\le1).
\] A signed difference of \(C\)-values of magnitude less than one is definable by solving the shift equation in the appropriate direction. Compact restrictions of \(\alpha\) are definable by (B.24) after a fixed integer translation, using the restricted analytic maps \(X\) and \(A\). Thus \(\theta\) and \(\kappa\) are definable on compact intervals in either case, since one of \(\theta,\chi\) is analytic.

Put \[
 y=\Phi_C(w,\theta(u)),\qquad
 G(u,w)=\kappa\big(\theta(u)+C(g^{-1}(y))-C(y)\big).
\] The signed difference tends uniformly to zero for \(0\le u<1\) as \(w\to\infty\), since \(y\ge w\), \(g^{-1}(y)-y\to0\) and \(C'\) is bounded on a tail. With \(n=n_0+k\), take \(w_k=X(n)\) in the first case and \(w_k=g(X(n))\) in the second. In either case \(C(w_k)=n\). Writing \(z=X(n+u)\), we have \(y=z\) in the first case and \(y=g(z)\) in the second. In both cases (B.24) gives \(C(g^{-1}(y))=A_\theta(z)\) and \(C(y)=n+\theta(u)\). Therefore \[
 G(u,w_k)=\kappa(A_\theta(z)-n)=H(n+u)-n,
\] as required by (A.1).

To identify the density, \(C'(x)=1/\partial_t^+\Phi_C(x,0)\) is definable. At \(x=X(n+u)\) we have \(C'(x)/B'(x)=\theta'(u)\) in the first case. In the second case \[
 C'(x)/B'(x)=\chi'(H(n+u))H'(n+u)\longrightarrow
 \chi'(\alpha(u))\alpha'(u)=\theta'(u)
\] by unit periodicity of \(\chi'\) and (22). Hence the definable quotient \(\widehat\beta/C'\) tends to \(1/\theta'(0)\) by (A.4) at phase zero and o-minimality. Returning to every phase in (A.4) proves \(R_*=\theta'/\theta'(0)\), which integrates to the claimed lift.~\(\square\)

\textbf{Special cases.} Every positive analytic one-periodic \(R\) with \(R(0)=1\) occurs, by taking \(\theta(t)=(\int_0^t R(s)\,ds)/(\int_0^1 R(s)\,ds)\). In particular \(\theta=\mathrm{id}\) gives additive cuts as in \cite[Lemma~4.1]{G11}. For \(P'(v)\ne P'(0)\) the two compositions in (B.14) are then not asymptotically equivalent. Choosing \(\chi(t)=t-\alpha(0)\) instead gives \(\theta=\alpha_0\), for which composition is exact by Theorem~B.8. Here the normalization of the cut is nowhere real analytic by \cite[Theorem~6.6]{T}. In this example the Pfaffian closure defines \(A\) by integration of the reciprocal shift derivative and is not exponentially bounded by Corollary~A.3.

More generally, (B.11) identifies the joint family \((a,y)\mapsto\tau_a(y)\) for any realization having either analytic lift with that of the corresponding example above, on \([0,2]\) times a common tail. This bounds the growth of the expansion of \(\mathbb R_{\mathrm{an}}\) by this restricted family. The ambient structure of the given realization may have other functions. No uniqueness of the base is claimed.

\textbf{Two examples at a single phase.} In the second construction prescribe \(\kappa=\chi^{-1}\). The following choices both have \(\kappa(0)=\alpha(0)\) and positive derivative. In each let \(v=\theta^{-1}(1/2)\), so \(c(v,v)=1\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Take \(\kappa(t)=t+\alpha(0)+\epsilon\sin(4\pi t)\) with \(0<4\pi|\epsilon|<1\). Identity (B.21) holds at \(v\), and \(\tau_v^{\circ 2}=S\) by (B.11) since \(\mathcal J_v=\mathcal J_0\). No other interior phase commutes with \(S\), because \(\kappa'(\theta(a))=\kappa'(0)\) fails for \(0<a<1\), \(a\ne v\). Thus one ordered pair at cut one, even an exact square root of \(S\), does not suffice in Proposition~B.9.
\item
  Take \(\kappa(t)=t+\alpha(0)+\epsilon(1-\cos(2\pi t))\) with \(0<2\pi|\epsilon|<1\). We have \(r(v)=1\), yet the two increments in (B.21) are \(t-\epsilon(1-\cos(2\pi t))\) and \(t+\epsilon(1-\cos(2\pi t))\). They differ on both sides of zero for small nonzero \(t\). Hence \(\tau_v\) does not commute with \(S\), so \(\tau_v^{\circ 2}\) cannot equal \(S\) as a germ. Nevertheless \(\tau_v^{\circ 2}(y)-S(y)\to0\) by (B.19), since \(r(1)=1\). Thus even convergence of the error to zero for one pair cannot replace the family hypothesis of Theorem~B.8.
\end{enumerate}

\textbf{Density in a common base.} Fix \(A,B\). Two realizations of (A) definable in a common o-minimal expansion have the same density, even when their samples and starting integers differ. Indeed the ratio of the two functions \(\widehat\beta\) from Theorem~A.2 has an extended limit by definability in the common structure. At \(X(n)\) it tends to one by (A.4) for both realizations, as \(n\) runs through all sufficiently large integers. Evaluation at \(X(n+u)\) now gives equality of the densities at every phase. Hence distinct densities in Proposition~B.11 preclude a common o-minimal expansion. For example \(R(t)=1+a\sin(2\pi t)\) for \(0<a<1\) gives continuum many pairwise incompatible realizations in this sense.

\clearpage
\begingroup
\small\raggedright

\endgroup

\clearpage
\section*{AI assistance}
ChatGPT (GPT-6.3 Astra), including the use of Codex, was used to develop and verify mathematical arguments, draft and revise the manuscript, investigate prior work, and prepare and check the \LaTeX{} source and PDF. The initial work covered cancellation, finite truncation, simultaneous expansion, descent, and estimates for the clock and composition errors.

Codex was used to reorganize the applications, check references to companion papers, revise proofs, and incorporate typesetting feedback. The mathematical work included the countable-subset argument, the isolated flat contact example, the estimates at the cut, an earlier uniform decay proof, the one-unit test, and a common proof for the two choices of Abel coordinate. Work on rigidity and exact composition included checking uniform domains, inverse iteration estimates, commutation on bounded intervals, and the direct comparison of Abel coordinates.

Further contributions included proving definability of the scale in the Pfaffian closure, deriving the individual commutation criterion, extending Theorem~B.10 to general limiting densities, proving smoothness of the drift and density by unit differences, refining the quantitative estimates, and constructing the example of a nonzero error tending to zero.

Claude Opus 5.6 provided AI reviews of successive drafts and suggested the normalized criterion, transfer and dimension comparisons, algebraic exclusions, speed and family tests, discrete comparison structures, flat examples and the unit-shift approach. It proposed the first density realizations, the use of deep iterates for exact composition, separation of the growth hypothesis from the decay estimate and the common-base density observation. It also suggested extending Theorem~B.10 to a coordinate for \(E_q\) and comparing the argument with \cite{CKP}. It proposed the normal form and the proof leading to Theorem~B.8 that \(r\equiv1\) suffices under (A), including the commutation argument between samples in Lemma~B.4. It subsequently suggested smoothness of the density, the shorter derivation of the composition errors from the normal form, the second family of analytic realizations and the example with one commuting interior phase.

Gemini 3.1 Pro provided AI reviews of successive drafts and contributed matched-logarithm calculations, a quadratic cancellation example and separation results for backward translates. It highlighted the decay of the difference between the two orders of composition with the unit shift. It reviewed the uniform estimates and the two choices of Abel coordinate and discussed limitations of the decay argument. It also reviewed the normal form and the general recovery argument.
\end{document}